\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[margin=27mm,top=26mm,bottom=27mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,microtype,booktabs,fancyhdr,xcolor}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true,bookmarksopenlevel=1]{hyperref}
\definecolor{coal}{HTML}{242424}
\definecolor{slate}{HTML}{494949}
\hypersetup{pdftitle={Gaussian translations in the diagonal Ramsey descent},
pdfauthor={Mack Grenfell},pdfsubject={A proposed bound for diagonal Ramsey numbers. AI-assisted research manuscript, 22 December 2026},
linkcolor=coal,citecolor=coal,urlcolor=coal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-3ex plus -.6ex minus -.2ex}{1.4ex}{\color{coal}\large\bfseries}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}{-2.25ex plus -.5ex minus -.2ex}{.9ex}{\color{coal}\normalsize\bfseries}}
\makeatother
\newtheoremstyle{paper}{7pt}{7pt}{\itshape}{}{\color{coal}\bfseries}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ind}{\mathbf1}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\op}{\mathrm{op}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\KL}{\operatorname{KL}}

\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\nm}[1]{\lVert #1\rVert}
\newcommand{\K}{\mathcal K}
\newcommand{\N}{\mathcal N}

\newcommand{\sref}[1]{\cite[#1]{S}}
\newcommand{\vref}[1]{\cite[#1]{V}}
\newcommand{\target}{2.9660764}
\newcommand{\exponent}{1.087240}
\newcommand{\fallback}{2.9810960}
\newcommand{\baseexp}{1.092291}
\begin{document}
\thispagestyle{first}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{23}{27}\selectfont\bfseries Gaussian translations in the\\diagonal Ramsey descent\par}
\vspace{8pt}
{\large Mack Grenfell\hfill{\normalsize 22 December 2026}\par}
\vspace{12pt}
{\small\textbf{Abstract.}
In Sukhatankar's descent for diagonal Ramsey numbers, several tests on the neighbourhoods of a random pair must hold for the same edge colour. We derive tests in which the colour rule is translated along the Gaussian coordinates of the limiting quadratic forms. The scores against which it is tested stay fixed. Averaging the translations puts two different Gaussian tilts on one probability space. We combine the resulting inequalities with ordered Poisson tests and with a separate improvement to the off-diagonal profile. The proposed bound is $R(k,k)<\target^k$ for all sufficiently large $k$. We include the graph argument, the analytic comparisons and the specifications and data for the finite checks.\par}
\endgroup
\section{Two bounds and their dependencies}\label{intro}
Write $R(k,\ell)$ for the least order forcing a red $K_k$ or a blue $K_\ell$ in every two-colouring of a complete graph. All logarithms are natural. Put $\mathcal R=\limsup_{k\to\infty}R(k,k)^{1/k}$.
\begin{theorem}[Proposed bound]\label{main}
With the public inputs specified below,
\[
                 \mathcal R\le \exp(\exponent)<\target .
\]
In particular $R(k,k)<\target^k$ for all sufficiently large $k$.
\end{theorem}
\begin{theorem}[Without translations]\label{fallback}
With the earlier tests and the new prices,
\[
                 \mathcal R\le \exp(\baseexp)<\fallback .
\]
\end{theorem}
Neither argument gives a numerical starting order. Both use the graph and scalar results in Sukhatankar's proposed proof \cite{S} and the uniform profile of \cite{V}. In the second theorem one can stop after the two profile improvements and use the older local tests all the way to the diagonal. The first theorem changes the tests near red degree $1/2$. It needs both profile improvements as well.

\medskip
\noindent{\small\textbf{Provenance and status.}
Research manuscript. Mack Grenfell directed the work. AI systems developed the arguments and calculations and drafted the text. Codex assembled and audited this version. The new proofs are written arguments with separate finite arithmetic checks. Mack Grenfell has not personally verified the mathematics. No human verification, peer review or priority is claimed. The earlier Lean theorem \texttt{Heat.Schedule.diagonal} in \cite{V} ends at $2.982453$.\par}
\newpage
\tableofcontents
\bigskip
\noindent\textbf{Reading the proof.}
Sections \ref{descent}--\ref{transport} explain where a better local inequality saves vertices. Section \ref{law} specifies the additional statement about the graph. Sections \ref{gauss}--\ref{mixtures} use it as a lemma. Section \ref{finish} proves both theorems given the finite checks. The supplements prove the graph lemma and give the arithmetic in a form that separates the numerical choices from the inequalities.

\smallskip
The starting point is Sohum Sukhatankar's score and joint limit \cite{S}, in the line of the book method \cite{Book} and work of Toru Tanaka \cite{Tan}. We use the version of the printed argument identified in the references, including its intermediate results. In particular the scalar conclusion of its Theorem 3.2 by itself would be insufficient. We also use Grenfell's pooled prices \cite{V} as a separate input. Earlier calculations in this project with bases $2.976197$ and $2.9698161$ motivated the comparison below. No estimate from either calculation is required.

\medskip
\noindent\textbf{Where simultaneity enters.}
The proof first keeps the colour of a random pair as an extra coordinate. The same conditional probability of red occurs in a translated ordinary test, a translated regular test and an untranslated test after inserting points. In Section \ref{strips} the first and third constrain different likelihood ratios against that one probability. Section \ref{mixtures} also uses the second test. The construction in Supplements \ref{fibres}--\ref{closing} is needed precisely for these two comparisons.
\newpage
\section{Prices for residual graphs}\label{descent}
A profile is a nonnegative continuous symmetric polygon $F$ on $[0,1]$ for which, uniformly over $k,\ell\ge2$,
\[
 \log(R(k,\ell)-1)\le (k+\ell)F(\ell/(k+\ell))+O(1).
\]
For $A>\mu F(1)$ and $\mu\ge0$ put
\[
 B_\mu(A)=\max_{y<1}\frac{\mu F(y)-yA}{1-y}
\]
over knots, including zero. Thus $B_0=0$ and $\mu\log(R(k,\ell)-1)\le Ak+B_\mu(A)\ell+O(1)$ by symmetry and interpolation.

\subsection{The score and its quantifiers}
We recall \sref{\S\S1--2}. A row set $I$ and the active column sets $U_j$ are disjoint in a complete graph avoiding a monochromatic $K_n$. A pivot in $I$ of colour $j$ restricts $I$ and, if present, $U_j$ to its neighbours of that colour. Call a sequence of pivots a history. A plan has row weight $w>0$, column weights $\mu_j\ge0$, thresholds $0<p_j<1$ in active columns ($\mu_j>0$) and prices $A_j$. Let $H^j_{iy}$ be the indicator of colour $j$ and set
\[
 \begin{aligned}
 h_j&=\frac{w\tau}{w\tau-\mu_j},&
 m_{ij}&=\sum_y H^j_{iy}\nu_j(y),&
 \Delta_{ij}&=m_{ij}-p_j-\beta_j,\\
 M_i&=\prod_j[\beta_j(\Delta_{ij})_+]^\tau,&
 \Psi&=\max\Big(\sum_i M_i\Big)^w
 \prod_j |\supp\nu_j|^{-\delta_0}\nm{\nu_j}_{\ell^{h_j}}^{-w\tau}.
 \end{aligned}
\]
Products use active columns. Maximise over probability vectors $\nu_j$ and $0\le\beta_j\le1$. The norms use counting measure. The penalty is fixed, $0<\delta_0<\min_{\mu_j>0}\mu_j$, and $\tau\asymp n$. An empty required set gives zero. Compactness and upper semicontinuity give a maximum.

A failure sequence has positive maxima with
\begin{equation}\label{priced}
 \min_j\beta_j\ge c,\qquad \max_i M_i/\sum M_v\le e^{-cn},
 \qquad \Psi_{\rm after}\le e^{-rA_j}\Psi
\end{equation}
for some fixed $c>0$ along a sequence with $n\to\infty$. The last inequality holds for both colours and all histories of $r$ pivots of colour $j$, for each fixed $C_0$ eventually for all $r\le C_0\log n$. Prices are admissible if this is impossible. For the plans below we require admissibility for every sufficiently small fixed penalty and power ratio. All two-column plans use $w=1$.

\begin{lemma}[Use of an earlier profile]\label{old}
Let $H$ be continuous on a closed interval $J\subset(0,1)$, possibly a singleton. Suppose that at each $x\in J$ and each limiting red degree fraction $d$ there is an admissible plan with active thresholds strictly below the corresponding fractions $d,1-d$ and
\begin{equation}\label{cost}
 (1-x)(A_1+B_{\mu_2}(A_2))+x(A_2+B_{\mu_1}(A_1))
       <(w+\mu_1+\mu_2)H(x).
\end{equation}
Then $H$ supplies a uniform profile bound on $J$. At $x=1/2$ one can restrict to $d\ge1/2$.
\end{lemma}
\begin{proof}
Otherwise take avoiding sets $W$ with unbounded positive excess, and pass to limits of $x=\ell/(k+\ell)$ and of the empirical red degree distribution, dividing degrees by $|W|$. Choose a support point $d$ and the plan there. Strict thresholds give a fixed fraction of rows with a common margin by weak convergence. Write $N=k+\ell$. The binomial bound gives $\log|W|=O(N)$. Use a row copy of $W$ and separate column copies, retaining colours between distinct labels and giving each row and its copy in column $j$ the opposite colour to $j$. Edges between columns are immaterial. We may use $n=3N$.

Maximise $\log\Psi+\sum_j A_j r_j$ over histories with $r_j$ pivots of each colour, including the empty history. Uniform vectors and shifts half the margin give a lower bound
\[
 (w+\mu_1+\mu_2)\log|W|-O(1+\delta_0 N+\gamma N),
 \qquad \tau=\lfloor\gamma N\rfloor.
\]
Write $(k_1,k_2)=(k,\ell)$. At a positive maximum $r_j<k_j$ since any surviving row extends the pivot clique. Column $j$ avoids orders $k_j-r_j,k_{3-j}$ in that order of colours, by the rule on equal labels. H\"older bounds its log contribution by $\mu_j\log |U_j|$. Adding $A_jr_j$ gives at most
$A_jk_j+B_{\mu_j}(A_j)k_{3-j}+O(1)$ by the earlier profile. A nonempty active column forces $k_j-r_j\ge2$. For an absent column use $A_jr_j$ alone.

Subtracting leaves $w\log\sum M_i=\Omega(N)$ by \eqref{cost} for sufficiently small fixed $\delta_0,\gamma$. Since $M_i\le\beta_j^\tau\le1$, the first two bounds of \eqref{priced} follow. All continuations obey the last one by maximality. This is a contradiction. 

There is also a direct way to use a single-column plan from the earlier list. Apply \vref{pp.~2--3, (1)} with its original design, including its dummy threshold. The slack in the active threshold permits the positive margin required there, which we may shrink also to clear the dummy constraint. For every walk in that formulation the nonempty active set obeys exactly the residual bound above and the other price contributes at most $A_l k_l$. Thus its walk constant may be taken to be the left side of \eqref{cost} times $N$, evaluated at the current ratio, plus $O(1)$. Take the error in (1) smaller than the strict gap. This proves the same conclusion without changing a support in the definition of a listed plan.
\end{proof}
For checking rectangles we interpolate the prices, thresholds and supports affinely in $d$ with fixed weights. Supporting inequalities survive by linearity. Since $-\log$ is convex, $A_j\ge-\log D_j-\mu_j\log p_j$ survives also. For affine $H$ it suffices to check \eqref{cost} at the four corners, since the gap is separately affine. This argument covers all degrees and uses no derivative test at knots.

\section{Which prices can be moved?}\label{transport}
For two active columns put $d_j=\lim(p_j+2\beta_j)\in[p_j,1]$ after extraction. Write $D_j$ for any upper bound on $e^{-A_j}d_j^{-\mu_j}$. The costs charged to the other column are
\begin{align*}
 J_p(t)&=(p+(1-p)t)\log(1+t(1-p)/p)+(1-p)(1-t)\log(1-t),\\
 \K_p(t)&=\sup\left\{t^2 b^2/2+\tfrac12\sum_i f_0(t\theta_i)\right\},
 \qquad f_0(x)=-x-\log(1-x).
\end{align*}
Here $0\le t<1$. Couple a Bernoulli $H$ of mean $p$ to finitely many independent standard normals $Z_0,Z_1,\ldots$, allowing extra randomness. Put $U=H/p-1$, $b=\E U Z_0\ge0$ and $\theta_i=\E U(1-Z_i^2)\ge0$ for $i\ge1$. This is \sref{(3.5)}, with both fees zero at $p=1$. Both fees decrease weakly in $p$, by convex order for the two-point density $1+tU$ and by independent thinning of successes for $\K$.

\subsection{A sharp range for the regular fee}
Let $\Phi,\phi$ be the standard normal distribution and density. Put $z=\Phi^{-1}(p)$ and $D=\phi(z)/p$ in the next proposition.
\begin{proposition}\label{tariff}
For $0<p,t<1$,
\[
              \K_p(t)=t^2D^2/2\quad\Longleftrightarrow\quad z+tD\le0 .
\]
\end{proposition}
\begin{proof}
The upper-tail half-space gives the lower bound. The ball theorem \sref{Theorem 55.1} identifies the supremum with $\sup_{\nu=m/2}\nu f_0(t\theta_\nu)$ over integers $m\ge1$, where $y$ is the $p$-quantile of a rate-one gamma of shape $\nu$ and $\theta_\nu=y^\nu e^{-y}/(p\Gamma(\nu+1))$. Its range includes $t<1$.

For every real $\nu>0$ set $a=\nu^{-1/2}$. Define $u(v)<1$ by $f_0(u)=v^2/2$ with the sign of $v$, and $h(v)=u(v)/v$, extended smoothly by $h(0)=1$. We prove
\begin{equation}\label{gamma}
         g=p\theta_\nu/a < H=\phi(z)h(-az).
\end{equation}
This uses the signed gamma deviation transform (cf.\ \cite{Har}). Quantile differentiation gives $g'=a(\nu-y)$, $g''<0$, $gg''-ag'+1=0$. Putting $v=-az$ we obtain
\[
 HH''-aH'+1=1-h^2-vhh'-vh+a^2(hh''+h').
\]
The first four terms vanish since $h^2+vhh'=1-vh$. Another derivative gives
$hh''+h'=-h(1+3h')/v-(h')^2$. For $u\ne0$,
\[
 \frac{v^2}{u^2}=\int_0^1\frac{2x}{1-ux}\,dx>\frac1{1-2u/3},\qquad
 h'+1/3=(1-2u/3-u^2/v^2)/u
\]
by strict Jensen. Hence $hh''+h'<0$, also at zero where $h=1-v/3+v^2/36+O(v^3)$. Both $g,H$ vanish at the endpoints, since $h(v)=O(1+|v|)$ by the inverse equation. At a nonnegative interior maximum of $g-H$ one would have $g'=H'$ and $gg''\le Hg''\le HH''$, a contradiction.

When $z+tD\le0$, $0<taD\le v$. Thus $t\theta_\nu<taD h(v)\le u(v)$. Since $f_0(x)/x^2$ increases on $(0,1)$, $\nu f_0(t\theta_\nu)<\nu(taD/v)^2 f_0(u(v))=t^2D^2/2$.

For completeness, at fixed $p$ the opposite strict inequality holds at large ranks if $z+tD>0$. Stirling's formula for the standardized gamma density gives on $|x|\le a^{-1/6}$
\[
 k_\nu(x)=\phi(x)\{1+a(x^3/3-x)+O(a^2(1+|x|^6))\}.
\]
Indeed its relative log density is $(a^{-2}-1)\log(1+ax)-x/a+x^2/2+O(a^2)$ and $a|x|^3\le\sqrt a$. The lower tail outside costs at most $\exp(-a^{-1/3}/2)$ by Chernoff. Integration gives distribution function $\Phi(x)+a(1-x^2)\phi(x)/3+O(a^2)$ on compact sets. The standardized quantile is $z_\nu=z+a(z^2-1)/3+O_p(a^2)$. Thus $g=(1+az_\nu)k_\nu(z_\nu)=\phi(z)(1+az/3+O_p(a^2))$. Substitution gives
\[
 \nu f_0(t\theta_\nu)=t^2D^2/2+a t^2D^2(z+tD)/3+O_{p,t}(a^2).
\]
\end{proof}

\subsection{Transport of a scalar exclusion}
A record fixes in each column a minimum density $p$, normalized weight $\mu$, cap $D$ and largest required regular coefficient $r_*$, counting $.12$. Keep the cap, change the minimum to $s$, and allow a new weight $0<\mu'\le c\mu$. With $\alpha=s(1-p)/(p(1-s))$ for $s<p$, take
\begin{equation}\label{transportfactor}
 c=\begin{cases}
 1 & s\ge p,\\
 \alpha & s<p,\ s\le .236,\ p\le .5,\ r_*\le .44,\\
 \alpha^2(1-r_*)/(1-\alpha r_*) &\text{otherwise}.
 \end{cases}
\end{equation}
Then $cJ_s(t)\le J_p(t)$ for $0\le t<1$ and $c\K_s(r)\le\K_p(r)$ for $0\le r\le r_*$. Indeed $J_p(0)=J'_p(0)=0$ and $J_p''(t)=(1-p)/[(1-t)(p+(1-p)t)]\ge\alpha J_s''(t)$ if $s<p$. Flipping failures independently to successes with probability $(p-s)/(1-s)$ multiplies the conditional normalized selector by $\alpha$. This scales $b,\theta_i$ by $\alpha$, and
\[
 f_0(\alpha x)=\alpha^2\int_0^x\frac{v}{1-\alpha v}\,dv
 \ge \alpha^2\frac{1-r_*}{1-\alpha r_*} f_0(x)\quad(0\le x\le r_*).
\]
Use $\theta_i\le1$. For the middle case let $y=-\Phi^{-1}(s)$. The boundary $y s/\phi(y)=\int_0^\infty e^{-v-v^2/(2y^2)}\,dv$ increases with $y>0$. At $s=.236$ it exceeds $.55$ since $\Phi(-.7192)>.236$ and $.236\cdot .7192>.55\phi(.7192)$. Proposition \ref{tariff} applies. Moreover
\[
 \frac{p(1-p)}{\phi(z)^2}
 =\int_0^\infty\int_0^\infty e^{-(u^2+v^2)/2+(u-v)z}\,du\,dv
\]
is even and convex in $z$. Hence $\alpha(\phi(\Phi^{-1}(s))/s)^2\le D_p^2$, where $D_p=\phi(z)/p$. Use the half-space lower bound at $p$.

\begin{lemma}\label{reuse}
The two-column exclusions of \sref{\S\S54--58} and \vref{pp.~4--10} used below persist under \eqref{transportfactor} applied independently to each column, provided the new threshold is at least $s$ and the new price at least $-\log D-\mu'\log p_{\rm new}$.
\end{lemma}
\begin{proof}
The formal result \texttt{Row.sound} is used only at the original sites, with their specified weights and density minima. For a transported site, apply \sref{Theorem 3.2} anew to a failure sequence. In its ordinary, regular and marginal tests the graph-dependent upper bounds enter only via the caps and $\mu' J,\mu'\K$ at the extracted densities. For the marginal spectrum all scales are at most one by finiteness of every rational subunit moment. At $.12$, the log moment series starts with at least half the variance times $.12^2$, so the old variance bands still apply. The Fourier lower bound on independent regular marginals depends only on the band, scales and chosen coefficients.

More explicitly, \sref{Proposition 54.1} uses $J(t)$ and the convex combination $\beta J(v)+(1-\beta)\K(r)$ with $0\le v\le t\le r$ and $t=\beta v+(1-\beta)r$. Keep the old upper budgets for both expressions. Its cutoffs, slopes and comparison with the independent minimum are then unchanged. For the increased caps in \cite{V}, keep both the ordinary and regular upper budgets at $t$, including in their difference, and the variance bound for the wider marginal. We detail why the Poisson window argument there applies to the new law.

Use the notation for compensated integrals in Section \ref{law}. On a finite window $E$ with bounded marks let $L_x^E=\exp(Z_E(x)-M_E(x))$. For branch $j$ put $b_j=x_j+t_j x_l$. In \eqref{ordered} use the desired $c_j\ge b_j$ on $E$ and $b_j$ elsewhere. The unshifted version of that inequality needs only \sref{(3.6)}. Multiply by $e^{M_{E^c}(b_j)}$ to leave the exponent $Z_{E^c}(b_j)$ outside and the discount $e^{-M_E(b_j)}$ on the right. The same argument at $x_j$ uses \sref{(3.7)}. Both outside factors are bounded below by $e^{-\Delta}$ with
\[
             \Delta=\sum_j \big(|Z_{E^c}(x_j)|+|Z_{E^c}(b_j)|\big).
\]
Mix the two tests in each branch, then sum and take the pointwise minimum. The minimum contains the regular pair and the window likelihoods, and no colour. Thus $e^{-\Delta}$ factors out in expectation by independence of disjoint Poisson restrictions and the regular pair. Its expectation tends to one by $L^2$ convergence of the tails. The right side is uniformly bounded by the undiscounted budgets. This gives precisely the upper bound (6) of \cite{V} with a vanishing error on removing the outside factor, uniformly in the chosen window intensities. The lower bound (5) and the variance payment (7) there now give the old contradiction. See Supplement \ref{arithmetic} for the records and their checks.
\end{proof}

\section{The joint law required near the diagonal}\label{law}
In the price tests all strengths $r,t$ are rational and belong to $[0,1)$. We take a common law for this countable set of strengths. The later continuity argument extends shifts, and no extension in the strengths is needed.
For a positive Hilbert--Schmidt operator $J$ let $Q_J(\xi)$ denote the $L^2$ limit of centred compressions of $\xi^\top J\xi$, with $\xi$ a sequence of independent standard normals. A trace of the full operator is never required. For a Poisson measure $N$ of intensity $\Lambda$ write
\[
 f(x)=e^x-1-x,\quad M(x)=\int f(x)\dd\Lambda,\quad
 Z(x)=\int x\dd(N-\Lambda),\quad dP_x=e^{Z(x)-M(x)}dP .
\]
For $x\ge0$ with $M(x)<\infty$, the integral exists in $L^2$ and the density has mean one, by finite windows, conditional Jensen and Fatou. The tilted intensity is $e^x\Lambda$.

\begin{theorem}[Common law]\label{sim}
Under \eqref{priced} with $w=1$ and both columns active, there is one limiting conditional law with the following data.
\begin{itemize}\setlength{\itemsep}{2pt}
\item The three objects $\xi$, a centred Gaussian pair $G=(G_1,G_2)$ with nonnegative covariance, and $N$ are independent. There are positive semidefinite Hilbert--Schmidt operators $J_1^*,J_2^*$ and nonnegative marks $x_1,x_2$. Put $Q_j=Q_{J_j^*}$, $R_j=Q_j+G_j$, $X_j=R_j+Z(x_j)$. Then
\[
 M(x_1+x_2)<\infty,\qquad \E e^{X_1+X_2}\le d_1^{-\mu_1}d_2^{-\mu_2}.
\]
\item The probabilities $I_j(\xi,G,N)=\Prob(\chi=j\mid \xi,G,N)$ refer to the original edge colour, and $I_1+I_2=1$. Write $I_j^z=I_j(\xi+z,G,N)$. For $l=3-j$, rational $0\le t<1$, $b=x_j+t x_l$, and every finite-support $z$,
\begin{align}
 \E I_j^z e^{R_j+tR_l+Z(b)}&\le D_j e^{\mu_l J_{d_l}(t)},\label{ord}\\
 \E I_j^z e^{R_j+tR_l+Z(x_j)}&\le D_j e^{\mu_l\K_{d_l}(t)}.\label{reg}
\end{align}
For $g\ge b$ with $M(g)<\infty$ we also have
\begin{equation}\label{ordered}
 \E_{P_g} I_j e^{R_j+tR_l}\le D_j e^{\mu_l J_{d_l}(t)-M(b)}.
\end{equation}
\end{itemize}
\end{theorem}
The star distinguishes quadratic operators from entropy functions. In \eqref{ordered} the colour is unshifted. Indeed this test follows from \sref{(3.6), (54.6)} by expanding $\prod(1+(e^{g-b}-1))$ on bounded finite windows in distinct ordered points, dividing the term of order $k$ by $k!$, and including the compensator. Exhaust and apply Fatou. The content beyond \cite{S} is the translation in \eqref{ord}--\eqref{reg} on this same law. Supplements \ref{fibres}--\ref{closing} prove the theorem.

Why retain the colour? Under a quadratic tilt the normal covariance generally differs in the two arms. The translation lets us increase either covariance by convolving with a chosen normal. Thus we can put both arms under one reference and use \emph{two} estimates against each of the same two conditional probabilities. Minimising separately before making the change of law would discard this information.

\section{Gaussian bids and compensated jumps}\label{gauss}
Let $t_1=r,t_2=t$ and use $l=3-j$ throughout. For $v=\Var G_1$, $w=\Var G_2$, define
\[
 V_1=(v+r^2w)/2,\quad V_2=(w+t^2 v)/2,\quad
 S=(1-t)^2v+(1-r)^2w,\quad s=\sqrt S .
\]
These are the independent marginal normalizations. Put $a_1=D/2$, $a_2=-D/2$ with any real $D$. With upper fees $K_j\ge\mu_l\K_{d_l}(t_j)$ and $J_j\ge\mu_l J_{d_l}(t_j)$ chosen with $J_j\ge K_j$, put
\[
 U_j=D_j e^{a_j-V_j+K_j},\quad W_j=D_j e^{a_j-V_j+J_j},\quad
 T_j=I_j e^{a_j+G_j+t_jG_l-V_j}.
\]
For the rest of the comparison use the matrix convention
\[
 C_j^0=2J_j^*,\quad A_j=C_j^0+t_j C_l^0,\quad
 \mathcal Q_j=Q_{A_j/2},\quad q_j=\log\E e^{\mathcal Q_j},\quad q_*=\sum_j\log\E e^{Q_j}.
\]
Also $b_j=x_j+t_j x_l$, $m_j=M(b_j)$. In this notation
\begin{equation}\label{basic}
 \E_{P_g} T_j e^{\mathcal Q_j}\le W_j e^{-m_j}\quad(g\ge b_j),\qquad
 \E_{P_{x_j}}T_j e^{\mathcal Q_j}\le U_j e^{-M(x_j)} .
\end{equation}
The second estimate and the first at $g=b_j$ allow every finite translation of $I_j$.

\subsection{Compression and association}
The full moment implies $\nm{C_1^0+C_2^0}_{\op}<1$ by compactness, independence and the one-dimensional normal integral. For nonnegative $A$ below this bound the log moment is $\frac12\sum f_0(c)$ over its eigenvalues. In particular $q_j,m_j$ increase weakly in $t_j$. For a compression $A^{(n)}$ to the first $n$ coordinates, choose $u>1$ with $u\nm A_{\op}<1$. The log moment at $u$ is at most
$u^2\nm A_{\HS}^2/[4(1-u\nm A_{\op})]$. The centred forms converge in $L^2$, hence the normalized densities converge in $L^1$. If their distance is $\eps_n$, the error in a normalized test is at most
$\eps_n\E e^{a_j+G_j+t_jG_l-V_j}$ under any independent mark tilt, uniformly in the translation. This remains true when averaging with a different shift law at every $n$.

In finite dimensions the density $e^{\mathcal Q_j-q_j}$ gives covariance $C_j=(1-A_j)^{-1}$, with compressed notation understood. Choose any $C\succeq C_1,C_2$. Average the allowed translations in arm $j$ with law $\N(0,C-C_j)$. Under $C$ the colour is again $I_j$, with the higher normal coordinates left untouched. We use this procedure before taking scalar limits, so there is no assumption of equivalence for infinite shifts.

For fixed positive multipliers the expected minimum of the two Gaussian bids is bounded below by using independent marginals. Factor out $e^{tG_1+rG_2}$, express the remaining minimum as an integral of products of upper-level indicators, and use association on the two increasing factors, including the factored exponentials. The same proof applies to the quadratic pair by Royen's Gaussian correlation inequality on symmetric convex sublevel sets \cite{Roy}, compression and passage at continuity points \sref{\S53}. These replacements are made only with the other multipliers independent of the pair being replaced.

After independent normal integration the minimum at log offsets $a,b$ equals
\[
 f_s(a,b)=e^a\Phi(-s/2-(a-b)/s)+e^b\Phi(-s/2+(a-b)/s)
\]
by comparing the log difference under the two exponential tilts. At zero it equals $\min(e^a,e^b)$. Write $F(S,D)=f_s(D/2,-D/2)$ locally. For $s>0$,
\begin{equation}\label{diff}
 F_S=-\frac{\phi(s/2)}{2s}e^{-D^2/(2S)} .
\end{equation}
Thus a variance floor gives a lower bound, and $F$ is convex in $S$ for $S\ge D^2$ by differentiation.

\subsection{A loss bound for positive jumps}
Let $R(z)=\Phi(z)/\phi(z)$. For $s_0>0$, $0\le h\le1$ call $P\ge0$ sufficient if, for every $z\in\R$,
\begin{equation}\label{mills}
 (1+P)R(-s_0/2-z)+(h^2+P)R(-s_0/2+z)\ge(1-h)^2/s_0 .
\end{equation}
Two supporting lines suffice whenever they certify this convex inequality, since $R(z)=\int_0^\infty e^{zu-u^2/2}\,du$.

\begin{lemma}\label{jumps}
If \eqref{mills} holds at some $h\le\min(r,t)$ and $s\ge s_0$, adding $(Z(b_1),Z(b_2))$ to the two log offsets reduces the expected minimum by at most the factor $e^{-P\sum M(x_j)}$, in the sense of a lower bound. With independent quadratic marginals in place of $Z(x_j)$ the factor is $e^{-Pq_*}$.
\end{lemma}
\begin{proof}
Suppress the subscript on $f_s$. Its partial derivatives $f_a,f_b$ are the respective summands and $f_{ab}=e^a\phi(-s/2-(a-b)/s)/s$. Condition \eqref{mills} says
\[
 (\partial_a+h\partial_b)^2 f=f_a+h^2f_b-(1-h)^2 f_{ab}\ge-Pf .
\]
This persists at a larger $h$, in reversed coordinates, and at a larger $s$ by convolution in $a$ with a normal of variance $s^2-s_0^2$ and mean minus half that variance. Integrate twice using $f_s(a+u,b+hu)\le e^u f_s(a,b)$ for $u\ge0$. The increment after subtracting its linear part is at least $-P(e^u-1-u)f_s(a,b)$. The mixed derivative in directions $(1,t),(r,1)$ equals $r f_a+t f_b+(1-r)(1-t)f_{ab}\ge0$, so simultaneous increments admit the sum of these lower bounds.

On finite windows with bounded jumps, differentiate the Poisson series as the intensity increases from zero to full strength, differentiating the compensator too. The derivative is at least $-P\sum M(x_j)$ times the current expectation. Integrate. On exhaustion the compensated integrals converge in $L^2$ and their exponentials in $L^1$ by convergence of expectations. Finally $c(\xi^2-1)/2$ for $0<c<1$ has compensated intensity $e^{-u/c}du/(2u)$ on $u>0$, by differentiation of its log moment. Sum over nonzero eigenvalues using independent measures in the two arms and the same limiting argument.
\end{proof}

\subsection{Starting the exclusion}
At $r=t=.40$ take $s'=\max(s,.37)$. Condition \eqref{mills} holds at $(.37,.40,0)$ by Supplement \ref{arithmetic}. Average \eqref{ord} to a common covariance, sum, use $I_1+I_2=1$ to take the minimum, then apply Lemma \ref{jumps} to the remaining marks. Separately use \eqref{ordered} at $g=B_0=\max(b_1,b_2)$, leaving the quadratic forms in the minimum. Replace them by independent marginals and apply the same lemma. We obtain
\begin{equation}\label{zeroloss}
 F((s')^2,D)\le \sum W_j e^{-q_j},\qquad
 F((s')^2,D)\le \sum W_j e^{-m_j}.
\end{equation}
Here the residual marks in the first test are under the original law, since we keep $e^{Z(b_j)}$ inside the bids. In the second test $M(B_0)\le\sum m_j$.

For each variance rectangle find $B\ge0$ excluding both allocations $(B,0),(0,B)$ on the right, possibly with \emph{different} $D$. To justify the interpolation put $\alpha_j=W_j e^{-a_j}$. For positive caps $\beta_j$ the strict reverse inequality
$F((s')^2,D)>e^{D/2}\beta_1+e^{-D/2}\beta_2$ for some $D$ is equivalent to existence of $z$ with
\[
 \beta_1<\Phi(-s'/2-z),\qquad \beta_2<\Phi(-s'/2+z).
\]
One direction uses $D=s'z$. For the other, neither cap can reach one. Choose $z$ giving equality in the first comparison. If the second is strict, decrease $z$ slightly. Otherwise the minimizing assignment at $D=s'z$ charges both coefficients at most their caps and gives an upper bound at every multiplier. Now interpolate $z$ linearly and the two caps geometrically between $(\alpha_1 e^{-B},\alpha_2)$ and $(\alpha_1,\alpha_2 e^{-B})$. Both strict comparisons persist by concavity of $\log\Phi$ (its derivative is $1/R$). Larger totals only decrease the caps for some allocation. Thus $B=0$ closes the rectangle, and otherwise
\begin{equation}\label{Bcap}
 \sum q_j<B,\qquad \sum m_j<B\qquad (r,t\le .40).
\end{equation}

\section{Two estimates against the same colour}\label{strips}
Write $T_i'=q_i+m_i$. For $r,t\le1/4$ we can extract more than \eqref{zeroloss}. On a finite compression simultaneously diagonalize $C_1,C_2$ by congruence to the identity and a positive diagonal matrix. Take the coordinatewise larger variance and undo the congruence to obtain $C$. Use $C$ and $P_{B_0}$ as reference. Let $X_j'$ be the likelihood of $C_j$ relative to $C$ and $Y_j'=dP_{b_j}/dP_{B_0}$. Within each pair the nontrivial coordinates or mark regions are disjoint, so the four variables are independent with mean one. By \eqref{ordered} with the original colour and \eqref{ord} averaged over translations, respectively,
\begin{equation}\label{two}
 \E T_j X_j'\le W_j e^{-T_j'},\qquad \E T_j Y_j'\le W_j e^{-T_j'} .
\end{equation}
Here and below normalized compressed estimates have errors tending to zero as in Section \ref{gauss}. Every conclusion is a continuous scalar inequality in the limiting moments.

\subsection{Likelihood variances}
For $j=3-i$ put $h_i=t_j$. Then
\begin{equation}\label{varlike}
 \log\E (X_j')^2\le 2(1-h_i)^2 q_i,\qquad
 \log\E (Y_j')^2\le 2(1-h_i)^2 m_i .
\end{equation}
Indeed for $0\le h\le1/4$ and $n\ge2$,
\[
 1+(2h-1)^n-2h^n\le 2(1-h)^2.
\]
There is equality at two. For odd $n$ bound by one, and for even $n\ge4$ use $1+(1-2h)^4\le2(1-h)^2$ by expansion. For marks the log moment is $\int e^{B_0}(1-e^{b_j-B_0})^2d\Lambda$ by Poisson integration, supported where $B_0=b_i$. Since $b_j\ge h_i b_i$, expand $e^{b_i}-2e^{h_i b_i}+e^{(2h_i-1)b_i}$.

For normals write the ratio of larger to smaller variance as $1/(1-b)$. Its log second moment cost is $-\tfrac12\log(1-b^2)$. On directions with larger variance from $i$, the $b$'s are positive generalized eigenvalues of $(A_i-A_j,1-A_j)$, by transforming the inverse covariances by inverse transpose. For a unit vector put $x=\ip{A_i u}u$, $y=\ip{A_j u}u\ge h_i x$. The quotient $(x-y)/(1-y)$ decreases in $y$. Min--max bounds the decreasing list by $(1-h_i)c/(1-h_i c)$ at the corresponding eigenvalues $c$ of $A_i$. The log cost at this bound is
$\frac12\sum_{n\ge2}(1+(2h_i-1)^n-2h_i^n)c^n/n$. This gives \eqref{varlike}.

Choose a convex combination $Z_j'$ of $X_j',Y_j'$ separately for each arm. Independence allows
\[
 \Var Z_j'\le V'_j=\tfrac12\{\exp((1-h_i)^2 T_i')-1\}.
\]
Indeed the minimum of $\lambda^2 u+(1-\lambda)^2 v$ is $(1/u+1/v)^{-1}$, and $1/(e^x-1)$ is convex for $x>0$. Use continuity for zero variance. The two $Z_j'$ remain independent.

\subsection{Two lower bounds on the random minimum}
Put $c=2\Phi(s/2)-1$. For $0\le S\le4/3$, $x,y>0$, $a=(x+y)/2$, $b=(x-y)/2$, we claim
\begin{equation}\label{quad}
 f_s(\log x,\log y)\ge a-\sqrt{c^2a^2+(1-c^2)b^2}.
\end{equation}
Use the equivalent normal bids $xe^{sZ/2-S/8},ye^{-sZ/2-S/8}$. Under the standard normal reweighted by $e^{-S/8}\cosh(sZ/2)$ let $J=|\tanh(sZ/2)|$. The subtracted amount is $a\,g(|b|/a)$ where $g(r)=\E\max(J,r)$ by symmetry. We have $g(0)=c$, $g(1)=1$. For $S>0$ let $p$ be the density of $J$, $H=\int_0^r p$ and $K=\int_r^1 u p(u)\,du$. Convexity of $g(\sqrt u)^2$ reduces by differentiation to
$(H-rp(r))K\le r^2p(r)H$. Up to an additive constant,
\[
 \log p(\sqrt u)=-\tfrac32\log(1-u)-2\operatorname{atanh}(\sqrt u)^2/S.
\]
Its coefficient at $u^n$ for $n\ge1$ is $(3/2-(2/S)\sum_{j=0}^{n-1}(2j+1)^{-1})/n\le0$. The function is decreasing and concave. If its derivative at $r^2$ is $-k$, then
$H-rp(r)=\int_0^r -t p'(t)\,dt\le2kr^2H$ and $K\le p(r)/(2k)$ by the upper tangent. The first estimate suffices if $k=0$. This proves convexity, hence the chord bound \eqref{quad}. At $S=0$ it is equality.

Apply \eqref{quad} to $x=e^{D/2}Z_1',y=e^{-D/2}Z_2'$ and use Jensen under the square root. By \eqref{two} and Gaussian association,
\begin{equation}\label{stripA}
 \cosh(D/2)-\sqrt{\sinh^2(D/2)+c^2+
       (e^D V'_1+e^{-D} V'_2)/4}
 \le W_1e^{-T'_1}+W_2e^{-T'_2}.
\end{equation}
In particular the factor for the moment $T_1'$ is $e^{-D}$.

For the second bound replace $S$ by $\max(.08,S)$ and take its whole range $[S_l,S_h]$. Choose
\[
 \rho=\frac{2D}{3S_h},\qquad 2k>1+\rho^2,\qquad
 k-1\le(1-3S_h/2)\sqrt{k^2-\rho^2}.
\]
Put $a=(k+\rho)/2$, $b=(k-\rho)/2$ and
\[
 N(x,y)^2=ax^2+(1-k)xy+by^2,\qquad
 \eta=\frac{4\phi(\sqrt{S_l}/2)e^{-D^2/(2S_h)}}{\sqrt{S_l}(2k-1-\rho^2)}.
\]
This positive form has determinant $\Delta=(2k-1-\rho^2)/4$ and $N(1,1)=1$. We obtain
\begin{equation}\label{stripB}
 F(S,D)+\eta(1-\sqrt{1+a V'_1+b V'_2})
       \le W_1e^{-T'_1}+W_2e^{-T'_2}.
\end{equation}
Indeed $f_s(D/2+\log x,-D/2+\log y)+\eta N(x,y)$ is convex. By homogeneity check $y=1$, $x=e^u$. The two second derivatives before the factor $\eta$ are
\[
 -\phi(s/2)e^{-(D+u)^2/(2S)} x^{-3/2}/s,\qquad \Delta/N(x,1)^3 .
\]
Set $w=ae^u+be^{-u}$, $w_0=2\sqrt{ab}$ and $L=\log(w+1-k)$. Then $L(0)=0$, $L'(0)=\rho$, and
\[
 L''=\frac{w_0^2+(1-k)w}{(w+1-k)^2}
 \le\frac{w_0}{w_0+1-k}\le\frac2{3S_h}.
\]
For the first bound the derivative in $w$ has numerator $(1-k)^2-2w_0^2-(1-k)w$, negative while the fraction is nonnegative since $w_0>|1-k|$. Consequently
$3L/2-(D+u)^2/(2S)\le-D^2/(2S_h)$. This proves convexity. Apply Jensen at $(Z'_1,Z'_2)$ and use $\E N\le\sqrt{\E N^2}$ and independence to get \eqref{stripB}.

\subsection{Why the strips join}
Start at $H=2B$ by \eqref{Bcap}. For fixed $r,t\le1/4$ and $D$, exclude \emph{all} nonnegative pairs with $L\le T'_1+T'_2\le H$ using either inequality. Only then set $H=L$. At the next step neither coefficient may increase. This ensures that the new total for the very same law is at most the previous one. No monotonicity of the exclusion itself is assumed. An endpoint zero finishes the box. Otherwise the final endpoint $T$ gives
\begin{equation}\label{Tcap}
                 q_*+\sum M(x_j)\le T .
\end{equation}
It is this coefficient-free bound that will be used when the coefficients rise again. In particular \eqref{varlike} is never invoked at $.40$.

\section{Small remaining moments}\label{mixtures}
Choose $r,t\le .40$ afresh. Hold these, $D$, the variance rectangle and the mark partition fixed throughout this section. Write $q=q_*$. Call marks small if $B_0=\max(b_1,b_2)\le9$, large otherwise, and use subscripts $s,L$ for restrictions. Put
\[
 m=\sum M_s(x_j),\qquad z=\sum M_s(b_j),\qquad
 m\le z\le B,\qquad q+m\le T.
\]
In all tests discard outcomes containing a large point and divide by the tilted probability of no such point. Extra tilts are made only on small marks. Thus for $x=x_j$ or $b_j$ the factor $e^{-M(x)}$ becomes
\[
 \exp\left(-M_s(x)+\int_L(1+x)\dd\Lambda\right)\le E_0 e^{-M_s(x)},
 \qquad E_0=e^{.00126B}.
\]
Indeed $(1+y)/f(y)\le .00126$ for $y\ge9$ and $M(B_0)\le B$. The colour now sees the same empty large configuration in every term.

Take losses $P,R$ from \eqref{mills} at a positive lower bound on $s$ with $h=0$ and $h=\min(r,t)$, respectively. Use the shifted regular test with marks left over, then the unshifted ordinary test with common small-mark tilt $B_0$ and quadratic forms left over. As for \eqref{zeroloss},
\begin{equation}\label{startmix}
 F(S,D)e^{-Pm}\le E_0\sum U_j e^{-q_j},\qquad
 F(S,D)e^{-Rq}\le E_0\sum W_j e^{-M_s(b_j)} .
\end{equation}

\subsection{A mixture with matching intensities}
For $.08\le d\le .44$ put $a=1-d$, $k=a/d$, $x=\max(x_1,x_2)$. On small marks define
\[
 e^G=a e^x+d e^{B_0},\qquad u_j=1-e^{x_j-G},\qquad
 e^{g_j}=e^G(1+ku_j).
\]
Here $G$ denotes a log intensity. Then $a e^{x_j}+d e^{g_j}=e^G$, $g_j\ge B_0$ and $0\le g_j\le(1+k)B_0$, so the required moments exist. Relative to $P_G$ put $L_y=dP_y/dP_G$, $Z_j'=a L_{x_j}+d L_{g_j}$. Both tests in \eqref{basic} use the original colour. Mix them and apply association and Lemma \ref{jumps} to the quadratic marginals to get
\begin{align}
 e^{-Rq}\E_{P_G} f_s(a_1+\log Z_1',a_2+\log Z_2')
 &\le E_0\sum_j \mathcal B_j,\label{mixed}\\
 \mathcal B_j&=aU_j e^{-M_s(x_j)}+dW_j e^{-M_s(b_j)}.\nonumber
\end{align}

\begin{lemma}\label{hel}
For any two positive mean-one variables $Z_1',Z_2'$ and $s>0$, the expectation on the left before the factor $e^{-Rq}$ is at least
\[
 F(S,D)-4\phi(s/2)\mathcal H/s,\qquad
 \mathcal H=1-\E\sqrt{Z_1'Z_2'} .
\]
For the mixture above, with $c_d=am+dz$,
\begin{equation}\label{hd}
 \mathcal H\le H_d=1.01^2\,\frac{1-d}{16d^3} c_d^2 .
\end{equation}
\end{lemma}
\begin{proof}
The identity $F_{DD}-F/4=-\phi(s/2)e^{-D^2/(2S)}/s$ compares $F(S,D+v)$ to the homogeneous solution $e^{v/2}f_a+e^{-v/2}f_b$ with matching value and derivative at zero. The latter exceeds the former by at most $4\phi(s/2)(\cosh(v/2)-1)/s$, by integrating the forcing against $2\sinh((v-u)/2)$ from $0$ to $v$ in either direction. Set $v=\log(Z_1'/Z_2')$, multiply by $\sqrt{Z_1'Z_2'}$ and average.

For the second assertion put $\lambda=e^G\Lambda$ and
\[
 A_j'=\int_s \frac{ku_j^2}{(\sqrt{1+ku_j}+\sqrt{1-u_j})^2}\,d\lambda .
\]
We show $1-\E\sqrt{Z_j'}\le(A_j')^2/(4ad)$ by projecting a two-dimensional vector onto a random direction. First work on a finite window. Let
\[
 \phi_0=\arcsin\sqrt d,\quad \Delta=\arcsin\sqrt{d(1+ku_j)}-\phi_0,
 \quad s_1=\sin\Delta,\quad c_1=\cos\Delta .
\]
Then $\sqrt{1-u_j}=c_1-s_1/\sqrt k$, $\sqrt{1+ku_j}=c_1+\sqrt k s_1$, and $A=A_j'=\int s_1^2d\lambda$. Set $p=A/(2\sqrt{ad})$ and
$\theta=\phi_0-(a-d)p-\int s_1c_1d\lambda+\int\Delta\,dN$.
The expected projection of $(\sqrt{a L_{x_j}},\sqrt{d L_{g_j}})$ onto $(\cos\theta,\sin\theta)$ equals
\[
 \Re\big[e^{i\phi_0}(\sqrt a e^{-A/(2a)-ip}
                    -i\sqrt d e^{-A/(2d)+ip})\big].
\]
Indeed a relative intensity $u$ contributes the exponent
$\int(\sqrt u e^{i\Delta}-1-(u-1)/2)d\lambda$. Its real part is minus half the integral of $|\sqrt u e^{i\Delta}-1|^2$, and its imaginary part is $\int s_1c_1d\lambda$ plus $-A/\sqrt k$ or $A\sqrt k$. The projection starts at one and has derivative
$-(e^{-A/(2a)}+e^{-A/(2d)})\sin p/(2\sqrt{ad})\ge-A/(2ad)$.
Its length bound gives the claim. Exhaustion is valid by the Poisson second moment formula since $\int u_j^2d\lambda<\infty$. The $L^2$ triangle inequality through the constant one gives
$\mathcal H\le(A_1'+A_2')^2/(4ad)$.

It remains to verify $A_1'+A_2'\le1.01(k/2)c_d$. At a point with $B_0=B'>0$ put $y=(1-x/B')/.4$. Since $B'\le x+.4\min x_j$, $0\le y\le5/7$ and the smaller mark is at least $yB'$. Decreasing it to this value at fixed $G,B'$ increases the left integrand by monotonicity of $(\sqrt{1+ku}-\sqrt{1-u})^2$. The right uses the lower bound $a f(x)+d f(B')+f(yB')$ for the integrand of $c_d$. Thus with
\[
 p=e^{-.4yB'},\quad r'=e^{(y-1)B'},\quad H_0=ap+d,\quad
 u_1=1-p/H_0,\quad u_2=1-r'/H_0
\]
it suffices to check
\begin{equation}\label{marktest}
 2H_0\sum_j\frac{(u_j/B')^2}{(\sqrt{1+ku_j}+\sqrt{1-u_j})^2}
 \le 1.01\{aN(1-.4y,B')+dN(1,B')+N(y,B')\},
\end{equation}
where $N(z,B')=e^{-B'}f(zB')/(B')^2=\int_0^z(z-t)e^{-(1-t)B'}dt$.
For $0<B'\le .005$ the squared denominator is at least $4-2u_j$ (use $k\ge1$), $u_j\le B'-x_j$ with the reduced marks, and
$(.4y)^2+(1-y)^2\le(1-.4y)^2+y^2$. Now $e^{.005}/(1-.005/2)<1.01$. At zero the original integrands vanish. Supplement \ref{arithmetic} checks the rest.
\end{proof}

\subsection{Using translations in just the regular term}
There is a second way to form the mixture. Keep the common covariance of Section \ref{strips} and its independent likelihoods $X_j'$. Put
\[
 h=\min(r,t),\quad u=\min(1,2\sqrt{1.16T}),\quad
 \alpha=(1-h)/(1-hu),\quad \kappa=\alpha^2(1+u)/4.
\]
Then $\sum_j (1-\E\sqrt{X_j'})\le\kappa\sum q_j$. Indeed $4q_*\ge\sum\nm{C_i^0}_{\HS}^2$ by the log moment series. Hence $\nm{A_i}_{\op}\le 2\sqrt{(1+t_i^2)T}$ and every eigenvalue $c$ is at most $u$. The generalized eigenvalue argument gives $b\le(1-h)c/(1-hc)\le\alpha c$, valid even above $.25$. A direction contributes to minus log affinity
\[
 -\tfrac14\log(1-b)+\tfrac12\log(1-b/2)
 =\tfrac14\sum_{n\ge2}(1-2^{1-n})b^n/n
 \le\tfrac14\alpha^2(f_0(c)-c^2/4).
\]
Since $f_0(c)\le c^2/[2(1-u)]$ if $u<1$, the bracket is at most $(1+u)f_0(c)/2$ also at $u=1$. Sum and use $1-x\le-\log x$.

Replace $Z_j'$ by $\widetilde Z_j=aL_{x_j}+dL_{g_j}X_j'$. Use the translated regular test averaged to $C$ and the unshifted ordered test, so
\begin{equation}\label{newmix}
 \E T_j\widetilde Z_j\le E_0 e^{-q_j}\mathcal B_j+o(1).
\end{equation}
Conditional on the marks, concavity gives
$\E_\xi\sqrt{\widetilde Z_j}\ge\sqrt{Z_j'}-d L_{g_j}(1-\E\sqrt{X_j'})/\sqrt{Z_j'}$.
These bounds are nonnegative. Multiply using conditional independence and drop the product of subtractions. Cauchy--Schwarz and $dL_{g_j}\le Z_j'$ give
\[
 \E dL_{g_j}\big(\sqrt{Z_l'/Z_j'}-1\big)\le\sqrt{2d\mathcal H}.
\]
The new affinity loss is therefore at most $H_d+(d+\sqrt{2dH_d})\kappa\sum q_j$.

\subsection{Eliminating the unknown moments}
Take a positive affine lower bound $F_0(S)$ for $F(S,D)$ on the box. Put $h_B=(1-e^{-B})/B$. Choose uniform constants $g,l,w',C>0$, $\Delta\ge0$ satisfying
\[
 \begin{aligned}
 g&\le1-E_0\sum U_j/F_0,& \Delta&\ge E_0\sum(W_j-U_j)/F_0,\\
 l&\le E_0h_B\min U_j/F_0,& w'&\le E_0h_B\min W_j/F_0,\\
 C&\ge4\phi(s/2)/(s F_0).
 \end{aligned}
\]
By \eqref{startmix}, \eqref{mixed} and Lemma \ref{hel},
\begin{equation}\label{three}
 \begin{aligned}
 g&\le Pm-lq,\\
 g&\le Rq+\Delta-w'z,\\
 g&\le Rq+d\Delta+C H_d-lc_d .
 \end{aligned}
\end{equation}
Indeed $1-e^{-x}\ge h_B x$ on $[0,B]$, $\sum q_j\ge q$, $W_j\ge U_j$, and $e^{-Rq}(1-CH_d)\ge1-Rq-CH_d$.

Alternatively set $l_m=l/h_B$, $l_q=l e^{-B}$. Each mark cost $x=M_s(x_j)$ or $M_s(b_j)$ satisfies $x\le B$ and $x\le z\le c_d/d$. Thus
$1-e^{-q_j-x}\ge x(1-x/2)+e^{-B}h_B q_j$.
If $1-c_d/(2d)<0$, use zero for the mark saving, which also implies the weaker displayed bound below. Apply Lemma \ref{hel} to \eqref{newmix} and maximize over $0\le\sum q_j\le B$ to get
\begin{equation}\label{four}
 g\le d\Delta+C H_d-l_m c_d(1-c_d/(2d))
       +B\max\{0,C(d+\sqrt{2dH_d})\kappa-l_q\}.
\end{equation}
This is convex in $c_d\ge0$ because $\sqrt{H_d}$ is linear there.

If $g>P\min(B,T)$ the first inequality alone is impossible. Otherwise $P>0$, $c_d\ge m\ge g/P$ and, putting $b_d=1-d-dR/w'$, $e_d=(1-d)T+d(\Delta-g)/w'$, we have for $b_d>0$
\begin{equation}\label{qmax}
 q\le\min\{(Pc_d-g)/l,(e_d-c_d)/b_d\},\qquad c_d\le\min(B,e_d).
\end{equation}
This uses $m\le T-q$ and $w'z\le Rq+\Delta-g$. Take increasing $d$ with $b_d>0$ at \emph{every} step. Exclude consecutive closed intervals for $c_d$, starting at $g/P$. For \eqref{three} substitute \eqref{qmax} in the last line and test endpoints and any crossing of the two lines by piecewise convexity. For \eqref{four} test endpoints. Since $z\ge m$, $c_d$ cannot decrease between steps, so an excluded upper endpoint is a valid next lower endpoint. The final upper endpoint is $\min(B,e_d)$, with an empty final interval also conclusive.

\section{From the certificates to the diagonal}\label{finish}
\begin{proof}[Proof of Theorems \ref{main} and \ref{fallback}]
Let $F_0$ now denote the coarse polygon of \vref{p.~10}, on $i/400$ with indices $0,4,5,\ldots,200$ and their reflections. It majorizes the uniform profile proved there. Supplement \ref{arithmetic} records the checks in the following order.
\begin{enumerate}\setlength{\itemsep}{2pt}
\item On indices 57 through 81 apply Lemmas \ref{old} and \ref{reuse} with $F_0$ for residual graphs. Reflect the improvements and round the intermediate heights up to obtain $F_1$. For example $F_1(.1775)=.396500$ in place of $.404491152432$.
\item On indices 81 through 122 repeat with $F_1$ for residual graphs, giving $F_2$. Both replacements match at both ends. In particular the intervals outside them retain proved bounds.
\item With $F_2$ fixed, apply Lemma \ref{old} at $1/2$ with height $\baseexp/2$. The transported and single-column plans cover $[.5,1]$. This proves Theorem \ref{fallback}.
\item For height $\exponent/2$ retain $F_2$. The 20 central plans exclude \eqref{priced} on $[.5,.548]$ by Theorem \ref{sim} and Sections \ref{gauss}--\ref{mixtures}. Indeed $v,w\le -2\sum\mu_j\log p_j\le8$ by independence, the full moment, centring and nonnegative covariance. All of this variance square is checked. Three transported plans cover $[.548,.62]$, and a single column covers $[.62,1]$. Apply Lemma \ref{old} again.
\end{enumerate}
In each case $\log(R(k,k)-1)\le2kH(1/2)+O(1)$. Adding one does not affect the root bound. The strict decimal comparisons in Supplement \ref{arithmetic} give the eventual assertions.
\end{proof}

\appendix
\clearpage
\section{Supplementary proof of the common law}\label{fibres}
We now prove Theorem \ref{sim}. The issue is the quantifier \emph{one}. An existence theorem for a good edge law at every separate choice of coefficients would not justify \eqref{two}, or even the induction over strips. We first describe the enlarged limit and then prove a single integrated inequality for that limit.

\subsection{Finite data and cited results}
The proof makes two changes to a pivot experiment. The first biases the pair of rows so that, given their types, the normal vector $\xi$ has a chosen mean $m$. Under this bias the quadratic score contains a new affine term,
\[
 Q_J(\xi)-Q_J(\xi-m)=2\ip{Jm}{\xi-m}+\ip m{Jm}.
\]
The second change removes the part of the score coming from a small set of leading singular directions. We will show that this removes \emph{exactly} the displayed affine term in the limit. Thus the colour sees the biased pair, while the score has its original law. This is the source of the translation.

Here is how the estimates fit together. Supplement \ref{lift} introduces a noisy normal observation of the pivot. Supplement \ref{product} puts both columns on a product space and chooses the singular directions after the observation. Supplements \ref{sample}--\ref{cancel} show that removing these directions is compatible with the graph price. This is the finite step, proved with the observation held fixed. Supplement \ref{closing} averages over observations, identifies the affine term by its projections and its squared norm, and only then fixes the types.

Operators between the row and column spaces use their respective probability measures. Write $\pi$ for $M_i/\sum M_v$ conditioned on
$|\beta_j/\Delta_{ij}-1|\le\tau^{-1/4}$ in \emph{both} columns. Suppressing a column index, put
\[
 d_n=p+2\beta,\quad s=\tau d_n/\beta,\quad
 L_i(y)=\tau(H_{iy}-m_i)/\Delta_i,\quad
 P=\tau(\zeta/\nu-1),\quad \zeta_y=\nu_y^h/\sum_z\nu_z^h .
\]
In this supplement $P$ may also denote a projection when so specified. By \sref{Proposition 4.1 and its proof}, retention has probability $1-o(1)$, $s\asymp n$, $m_i=d_n+o(1)$ uniformly, $L\ind=0$, $\nm L_\infty=O(n)$ and $\nm L_{\op}=O(1)$. The variables $P,Lg,L^*f$ have bounded absolute exponential moments at a fixed positive parameter uniformly for $|f|,|g|\le1$. The entropy bound (4.3) there also holds. In particular $X=LL^*/s$ and $L^*L/s$ have such tails, even with one argument fixed, by using a row or column divided by $O(n)$ as test function.

Use the following particular parts of \cite{S}.
\begin{enumerate}\setlength{\itemsep}{3pt}
\item Theorem 6.1 on the two kernels together gives $X_j=Q_j+G_j+Y_j$ as positive kernels on the original spaces. These names also denote their limiting entries. The quadratic approximations use bounded separate multipliers and squares of
\[
 H(i,v)=\sqrt n\ip{a_i}{b_v},
 \quad\dim a=O(n),\;\max_i\nm{a_i}=O(1),\;
 \Prob\{\sqrt n|\ip{a_i}u|>x\}\le C e^{-cx^2}
\]
for unit $u$, and similarly for $b$ (condition (6.1) there). Entries have bounded moments of all fixed orders as in \S49. The $Y$ approximations use centred match counts.
\item Use Theorem 48.1 (conditional Poisson counts), the type construction of \S49, Lemma 27.1 and \S50 for independence, and \S\S51--52 for the marks and removed overlaps. Theorem 53.1 transfers the rectangles of Theorem 26.1 and Corollary 33.2 to the conditional tests in the proof of Theorem 3.2. In particular this gives the full moment, the marginal tests and all ordered tests for the original colour.
\item Proposition 26.2 supplies the opposite regular tilt used in Supplement \ref{product}. Lemma 32.1 and the entropy maximization (32.1) are the sampling inputs. The fixed-temperature argument in Supplement \ref{sample} replaces the larger-clique sampling of \S37 for our added tests. We derive the modified history inequality explicitly.
\end{enumerate}

\subsection{One subsequence before choosing a fibre}
Enumerate the $H$ entries of a countable sequence of approximations to the two $Q_j$. For each finite rational linear combination $Z_0$ stack the arrays, with the coefficients on one side. A finite union bound preserves the directional tails, so write again $Z_0=\sqrt n\ip{a_i}{b_v}$. In Supplement \ref{lift} we construct a bounded positive row function $C_i$ and a bounded covariance correction approximable to arbitrary $L^2$ accuracy by finite sums of products of separate row functions. Include $C_i$ and all the partition indicators for all these approximations for every stack in the types \emph{before} taking the joint limit.

Take a common further subsequence for these data, the type coordinates, $H$, the two decompositions, the actual colour $\chi$, the count stages and deleted contributions of \sref{\S49}, and the bounded-cutoff scores below for integer cutoffs and rational strengths. Tightness follows coordinatewise, hence on the countable product, using the indicated moment bounds. Finite-partition coefficients may be taken convergent. Use summably accurate subsequences of the $L^2$ approximations. In particular the covariance corrections are measurable in the limiting type pair $u$. Let $\rho$ be its law and $P_u$ a regular conditional law of all retained data. Use the countable algebra of rectangles cut at continuity points.

Here is why the original conclusions hold with the extra conditioning. Theorem 48.1 explicitly permits further countably many bounded row functions. The rectangle arguments of \S50 apply to these separate multipliers. Conditional mixed cumulants involving at least three Gaussian entries vanish by Lemma 27.1 and the count approximation. For a nonnegative finite combination $N_0$ of prefix counts and a Gaussian linear combination $Z$, this makes $\log\E_u e^{aN_0+bZ}$ quadratic at most in $b$, by analyticity. For $a\ge0$ its difference from $b^2\E_u Z^2/2$ is nonnegative and subquadratic by H\"older with conjugate exponents tending to one and infinity, respectively. It is therefore constant in $b$. This gives independence of the counts from the joint Gaussian family. The pairing of $G_j$ with a separately weighted $H$ is $O(n^{-1})O(\sqrt n)$ by trace duality, so $G$ is independent of the $H$ family conditionally. Orthonormalize the latter in order, skipping dependent entries. This yields $\xi$. The limits of the centred square approximations lie in its second chaos. The square tests of Theorem 6.1 on type rectangles give $\E_u Q_j\ip{h}{\xi}^2\ge0$ for every finite $h$ by rational approximation. Thus the coefficient matrices are positive semidefinite, and their squared Hilbert--Schmidt norms are bounded by $\E_u Q_j^2/2$.

\subsection{Transfer with the added type coordinates}
For the unmarked tests intersect the sets of Theorem 26.1 with a rectangle of the enlarged algebra. The inequality is uniform over \emph{all} row rectangles. At fixed cap the score function is bounded and continuous in the score, with the edge colour a discrete coordinate. Thus the inequality passes to the joint limit. In particular the test with score $X_1+X_2$ bounds its conditional exponential moment. The conditional means of the three components are zero by the vanishing operator norms. Conditional Jensen on finite mark windows now gives $M(x_1+x_2)<\infty$, since the log moment of the retained compensated Poisson integral is the integral of $f$ on that window.

For clarity consider the ordered test of order $k$ in one prefix window of \sref{\S51}. Let $\kappa_u$ be the conditional outcome law counting all ordered tuples of distinct points in this window, with tuple $z$ recorded. Put $S=X_j+tX_l$ and $B(z)=\sum_{a=1}^k b(z_a)$ for $b=x_j+t x_l$. The isometry in \S51 identifies the $x_j$ as limits in $L^2(\E\Lambda)$ of the linear combinations of prefix marks. Their nonnegativity and the mean error estimate for removing $B$ are those of Lemma 52.1 and the conclusion of \S52. Only the integrated error estimate is needed for deletion. Its absolute error bound remains valid with an extra type indicator. In the proof of the match identity one also uses products of separate row functions, a class unchanged by multiplication by type rectangle indicators. No change of measure on the pair has yet been made.

On any measurable set $C$ of tuples the law of $S-B$ under $\ind_C\kappa_u$ is $\Lambda^{\otimes k}(C)$ times the original law of $S$. Indeed the factorial weights cancel the Poisson probabilities for the selected $k$ points, leaving the same independent remaining process and the original compensator. This calculation omits the colour. In particular the signed mean of $S-B$ on $C$ is zero. The \emph{capped} test keeps the colour.

Here are the hypotheses of Theorem 53.1 for this application. For a tuple cylinder $C$, first take a prefix long enough to read it. At every fixed count stage enumerate the two row patterns for the ordered representatives as in \S53 and intersect each rectangle with the desired type rectangle. The number is still $O(n^{2k})$ with the stage and prefix fixed. Corollary 33.2 with exponent $2k+1$ bounds the sum of the capped tests minus the cap times the signed deleted scores, with vanishing total error. For convergence of these three sums (capped test, mass, signed score), first let $n$ grow at fixed stage and deletion threshold. Multiplicity is bounded by the $k$th power of the prefix match count, which has all fixed moments. Then increase the count stage to separate the groups as in \S47. Lemma 52.1 bounds the overlaps for distinct groups, so union losses can be added. Finally decrease the deletion threshold to zero. The weighted mean estimate at the end of \S52 and the Lipschitz bound by the fixed cap give the limiting score $S-B$ in all three sums. Each convergence here is on the previously chosen type continuity sets. Diagonal choices of errors for a fixed test do not change that limit.

The signed correction therefore integrates to zero even with the added rectangle. Theorem 53.1 gives domination first on the countable algebra and then, on almost every fibre, on the tuple sigma field. Removing the cap and multiplying the measure inequality by $e^B$ gives \sref{(3.6)} for all nonnegative tuple tests on this window. Increase the prefix and use monotone convergence. This proves the original conclusions on the enlarged types. Simply conditioning a previously selected good law would not suffice.

\subsection{The integrated assertion}
On each fibre write $Z_0=\ip m\xi$ in the above order. Its coordinate vector $m=m(u)$ has finite support. Fix $j$, $l=3-j$, a rational $0\le t<1$ and either choice in the table.
\[
\begin{array}{lll}
\toprule
 & b & c\\ \midrule
 \text{ordinary}&x_j+t x_l&\mu_l J_{d_l}(t)\\
 \text{regular}&x_j&\mu_l\K_{d_l}(t)\\ \bottomrule
\end{array}
\]
Put $J=J_j^*+tJ_l^*$, $R=G_j+tG_l+Z(b)$, $\mathcal D=e^{-A_j}d_j^{-\mu_j}e^c$, and $h_\Gamma(x)=\min(\Gamma,e^x)$.
We will prove for every type rectangle $E$ and integer $\Gamma\ge1$
\begin{equation}\label{integrated}
 \int_E C_i\,\E_u\!\left[e^{\ip m\xi-\nm m^2/2}
 \ind_{\chi=j} h_\Gamma(Q_J(\xi-m)+R)\right]d\rho
 \le \mathcal D\int_E C_i\,d\rho .
\end{equation}
The symbol $C_i$ here denotes its type limit. Every finite estimate proving this inequality works along the given joint subsequence. No new conditioning on the Gaussian observation is introduced in the definition of the colour.

\section{A Gaussian observation of a pivot}\label{lift}
\subsection{Finite convex comparison}
We need only the finite affine-maximum case of van Handel's comparison \cite{VH}. For a centred vector $X$ with $\Prob(|\ip uX|>x)\le2e^{-x^2/2}$ on unit directions, one has $\E f(2cX)\le\E f(W)$ for a universal $c>0$, a standard normal vector $W$ and every finite maximum of affine functions. A fixed directional subgaussian constant is absorbed by rescaling. We give the reduction to the classical majorizing-measure theorem \cite{Tal} too, so the proof does not depend on a particular transcription of the comparison.

For finite $T$ containing zero, let $w(T)=\E\sup_{u\in T}\ip uW$ and $r(T)=\sup_T\nm u$. Then
\[
 \nm{\sup_T\ip uX}_{L^p}\le C(w(T)+\sqrt p\,r(T)),\qquad p\ge1.
\]
Indeed the majorizing-measure theorem gives nets $T_m\subset T$ with
\[
 |T_m|\le 2^{2^m},\qquad \sup_u\sum_m 2^{m/2}\operatorname{dist}(u,T_m)\le Cw(T).
\]
We may take $T_m=T$ eventually. Choose $l$ with $2^l\le p<2^{l+1}$. The maximum on $T_l$ costs $O(\sqrt p\,r(T))$ by the tail bound. For later levels union bound over pairs of consecutive approximants. The maximum absolute increment divided by its distance and $2^{m/2}$ over $m>l$ has tail at $z$ at most $\sum_{m>l}2\exp((2\log2-z^2/2)2^m)$ for large $z$, hence bounded $L^p$ norm. Telescope.

Subtract an affine support at zero so $f=\max(0,\max_i(\ip{u_i}x-b_i))$, $b_i\ge0$. Let $a=\E f(W)>0$ (the zero case is immediate). Group slopes by $b_i\le a$ and $2^ja<b_i\le2^{j+1}a$, $j\ge0$, adjoining zero to each group. The first group has width and radius $O(a)$ since its supremum is at most $f(W)+a$ and the width dominates $\nm{u_i}/\sqrt{2\pi}$ for each slope. Group $j$ has width at most $3\cdot2^ja$ and radius $O(2^ja/\sqrt{j+1})$. Indeed $\E(\ip{u_i}W-2^{j+1}a)_+\le a$ and $\E(Z-z)_+\ge\phi(z+2)$ for $z\ge0$ by integrating on $[z+1,z+2]$. If $z=2^{j+1}a/\nm{u_i}$, this gives $\phi(z+2)\le z\,2^{-j-1}$, forcing $z\gtrsim\sqrt{j+1}$. Apply the moment estimate with $p=j+2$. After scaling by $2c$ the expected positive excess in this group is at most $2^ja(C'c)^{j+2}$ by the moment bound. Together with $O(ca)$ for the first group this sums to at most $a$ for small fixed $c$.

\subsection{Coupling and correction}
Apply this to $X_v=\sqrt n(b_v-\E b)$, $v\sim\pi$, on the support of $\pi$. There is a coupling to $W$ with
$\E[W\mid v]=m_v=cX_v$ and conditional density proportional to $e^{-V_v}$ with $\nabla^2 V_v\succeq I$. To construct it minimize
\[
 \E\log\sum_v\pi_v e^{a_v'+\ip{u_v}W}
       -\sum_v\pi_v(a_v'+\ip{u_v}{m_v})
\]
fixing one affine function to zero. If their maximum $f$ is nonaffine, $\E f(m_v)\le\E f(W/2)<\E f(W)$ by adding independent nondegenerate normal noise and strict Jensen for a nonaffine convex function under a full-support law. If $f$ is affine all slopes coincide, hence vanish, and maximum exceeds average unless all constants vanish. The homogeneous recession bound is positive on the unit sphere, so compactness and the bounded log-sum error give coercivity. Differentiation gives the prescribed masses and means when the normalized summands are used as conditional probabilities given $W$. The omitted constraints follow by summing. The conditional potential is quadratic plus convex log-sum minus affine.

Conditionally put $\zeta_v=W-m_v$, $\Sigma_v=\Cov(W\mid v)$. By Brascamp--Lieb \cite{BL}, $\Var_v g\le\E_v\nm{\nabla g}^2$ also after linear tilts. Applied to linear functions this gives $\Sigma_v\preceq I$ and $\E_v e^{\ip z{\zeta_v}}\le e^{\nm z^2/2}$ by integrating the log moment Hessian. Here $\E_v$ means conditional on $v$. The cumulant tensor $T_j$ of $\zeta_v$ has squared Hilbert norm $O_j(n)$ for $j\ge2$. Indeed define $P_j$ by the Taylor coefficients $P_j/j!$ of $e^{\ip z{\zeta_v}}/\E_v e^{\ip z{\zeta_v}}$. The positive degrees are centred. For symmetric tensors $A$, the variance inequality and differentiation in $\zeta_v$ give
$\E_v\ip A{P_j}^2\le(j!)^2\nm A^2$ by induction on slices. Each slice of $T_j=\E_v\zeta_v\otimes P_{j-1}$ has norm at most $(j-1)!$.

For $j\ge3$ the mean square over $i$ of $T_j[a_i^{\otimes j}]$ is $O_j(n^{1-j/2})$, since the moment operator of $a_i^{\otimes j}$ has Hilbert--Schmidt norm $(\E_{i,k}|\ip{a_i}{a_k}|^{2j})^{1/2}=O_j(n^{-j/2})$. Thus for fixed $\theta=1/c$, moment--cumulant identities and uniform Taylor truncation using the subgaussian bound at larger arguments give in $L^2(\pi^2)$
\[
 \E_v e^{\theta\ip{a_i}{\zeta_v}}=\exp(\theta^2 q(i,v)/2)+o(1),\qquad
 q(i,v)=a_i^\top\Sigma_v a_i.
\]
The kernel $q$ factors through $a_i\otimes a_i$ and $\Sigma_v$. The former map has fourth Schatten norm $O(n^{-1/2})$ by the fourth overlap moment. The latter has Hilbert--Schmidt norm $O(\sqrt n)$. Truncating the former at rank $L$ gives product error $O(L^{-1/4})$ in Hilbert--Schmidt norm. In the singular decomposition of $q$ keep the first $L$ terms above a fixed small cutoff. Their singular functions are bounded by $\nm q_\infty$ divided by the cutoff, by the singular equations. Quantizing and clipping gives the promised bounded product-partition approximations.

\subsection{A change of measure on the pair}
With $0<p<1$ now an observation parameter, take a fresh independent standard normal $N'$ and set
\[
 Y=\sqrt p W+\sqrt{1-p}N',\quad \rho_Y=\mathcal L(v\mid Y),\quad
 F_i=\exp\left(\theta\ip{a_i}Y/\sqrt p-
                 \theta^2(1-p)\nm{a_i}^2/(2p)\right).
\]
Put $C_i=\E_Y F_i=e^{\theta^2\nm{a_i}^2/2}$ and
$d\mathcal M=F_i\,d\pi(i)d\rho_Y(v)d\Prob(Y)$. Its pair density relative to $\pi^2$ is $\E_v e^{\theta\ip{a_i}W}$, independent of $p$ and bounded in every fixed $L^r$ by Jensen and the Gaussian marginal. The preceding approximation makes it
$\exp(Z_0+\theta^2 q/2)+o_{L^1}(1)$. In particular the centring error $\sqrt n\ip{a_i}{\E b}$ tends to zero in $L^2$ since $\nm{\E b}=O(n^{-1/2})$ \emph{and} $\nm{\E a_i a_i^\top}_{\op}=O(1/n)$. Uniform moments justify multiplication by any retained variables with all fixed moments.

For $|f|\le1$ the variance over $W$ of $\E_i f(i)e^{\theta\ip{a_i}W}$ is
\[
 \E_{i,k} f(i)f(k)C_i C_k(e^{\theta^2\ip{a_i}{a_k}}-1)=O(n^{-1/2}).
\]
Multiply the centred quantity by any bounded function of $v$ and use Cauchy--Schwarz. Passing on all type rectangles yields $e^{\theta^2 q/2}\E_u e^{Z_0}=C_i$ almost surely. Hence the limiting density is
\begin{equation}\label{density}
                    C_i e^{\ip m\xi-\nm m^2/2}.
\end{equation}
In particular $\nm m$ is bounded for the fixed stack. This changes only the type mass and the mean of $\xi$. It preserves the conditional law of the other retained variables given types and $\xi$, including the original colour.

The posterior has exponentially small atoms with probability tending to one for all sufficiently small fixed $p$. Indeed on $\nm Y^2\le Cn$ the density of $Y$ given $W$ relative to its Gaussian marginal is at most
$(1-p)^{-\dim(W)/2}\exp(\sqrt p\ip YW/(1-p))$.
Conditioning on $v$ and using $\nm{m_v}=O(\sqrt n)$ and the conditional moment bound gives $e^{O(\sqrt p)n}$. Take $C$ large and use \eqref{priced}. Also
\begin{equation}\label{mass}
 \E_Y F_i F_k=C_i C_k e^{\theta^2\ip{a_i}{a_k}/p}.
\end{equation}
Thus $\E_i F_i$ concentrates about $\E_i C_i$ at fixed $p$ and its limiting second moment is bounded independently of $p$.

\subsection{How much spectral mass can an observation reveal?}
\begin{lemma}\label{top}
Let $c$ be any vector of norm at most one in a finite Hilbert space coupled to $W$, and $\nm{\E cc^*}_{\op}\le C/n^2$. Put $T_Y=\E[cc^*\mid Y]$. For $0<\eps<1$, $r=\lfloor n^{1+\eps}\rfloor$,
\[
 \E\sum_{j\le r}\lambda_j^\downarrow(T_Y)
 \le 24p/(1-\eps)+O_{\eps,C}(n^{-(1-\eps)/4}).
\]
\end{lemma}
\begin{proof}
The observation is made with noise independent of $(c,W)$. Use entropy $S(M)=-\tr M\log M$ and relative entropy $D(M\Vert H)=\tr M(\log M-\log H)$ on positive trace-one matrices, on their supports. We recall the two matrix inequalities needed here. Joint convexity follows by writing $D$ as
$\ip{\sqrt M}{-\log(L_H R_M^{-1})\sqrt M}_{\HS}$ for left and right multiplication. For positive definite matrices integrate the resolvent formula for $-\log$ over $s>0$. Its integrand is
\[
 \ip{M}{(L_H+sR_M)^{-1}M}_{\HS}-\tr M/(1+s),
\]
convex by taking the supremum over $Z$ of $2\Re\ip MZ_{\HS}-\ip Z{(L_H+sR_M)Z}_{\HS}$ in the first term. Regularize at zero. A two-outcome projection cannot increase relative entropy. Average both matrices under sign change between the two subspaces, then average unitaries within each block, using convexity and invariance. The resulting entropy is binary. Averaging over the whole space also gives nonnegativity.

For any trace-one random state $M_W$ put $\bar M=\E M_W$ and $M_Y=\E[M_W\mid Y]$. Then
\[
 \E D(M_Y\Vert\bar M)\le p\,\E D(M_W\Vert\bar M)\le p S(\bar M).
\]
For $p=l/L$ write $W=L^{-1/2}\sum_{i=1}^L W_i$ with independent standard normal increments and generate the remaining data conditionally on $W$. Reveal a uniform subset of $l$ increments. Its normalized sum has the required joint law with $W$. Revealing coordinate $i$ after a subset $J$ of the prefix has information increment
$\E D(M_{J\cup\{i\}}\Vert M_J)=\E S(M_J)-\E S(M_{J\cup\{i\}})$,
where subscripts mean conditional expectation. Joint convexity bounds it by the full-prefix increment, since independence gives the second conditional expectation even given $i$. Average and telescope, using inclusion probability $p$. Conditioning only on the sum cannot increase information. Degrade from rational $p'>p$ with Gaussian noise and let $p'\downarrow p$.

Let $T=\E cc^*$, $a_0=2\log n-\log C$, $a_j=2^j a_0$ and $\delta=(1-\eps)/8$. For large $n$, $\log r\le(1-2\delta)a_0$. In a spectral block $P$ of $T$ with eigenvalues in $(e^{-2a},e^{-a}]$, $a=a_j$, put $w=\tr PT$. Apply the information bound to $P\E[cc^*\mid W]P$ augmented by a scalar of complementary trace. The mean entropy is bounded above in the form $S(\bar M)\le(2a+1)w$. At each $Y$ measure the leading $r$ directions of $PT_YP$ in the non-scalar part. Their probabilities are $x_Y$ in $M_Y$ and $y_Y\le re^{-a}$ in $\bar M$. Binary entropy comparison with exponential parameter $\delta a$ gives
\[
 D(M_Y\Vert\bar M)\ge\delta a x_Y-\log(1+y_Y(e^{\delta a}-1))
 \ge\delta a x_Y-e^{-\delta a}.
\]
Thus $\E x_Y\le3pw/\delta+e^{-\delta a}/(\delta a)$. Sum the blocks. The top sum is subadditive on the decomposition into $T_Y^{1/2}PT_Y^{1/2}$, each with the nonzero spectrum of $PT_YP$. The null space of $T$ remains null almost surely. The $w$ sum to at most one and the errors sum geometrically or faster.
\end{proof}

\section{The two columns and the spectral split}\label{product}
Use $\nu=\nu_j\otimes\nu_l$, $L_i=L_i^j+L_i^l$, and $P=P_j+P_l$ on this product. Set $B_v^a=H^a_v/m_{va}-1$ for $a=j,l$. With $H_1=1+B_v^j$ and an opposite factor $H_2$ of column mean one define
\[
 B_v(y,z)=H_1(v,y)H_2(v,z)-1,\qquad
 L_i B_v=L_i^j B_v^j+L_i^l(H_2(v)-1).
\]
Subscripts 1 and 2 on these factors denote the pivot and opposite positions. The response has bounded operator norm by marginal integration and the same exponential tests by Cauchy--Schwarz. Its row Gram is $s_j X_j+s_l X_l$. The cross terms in $L^*L/n$ have exponential tails by applying one adjoint test to a fixed column of the other response divided by $O(n)$. Throughout $L_i g$ denotes integration against the column law.

\subsection{Zero and ordinary strengths}
At $t=0$ take $H_2=1$ and one may omit the second column in the trial law, leaving it unchanged. For the ordinary test take $H_2=1+tB_v^l$. This costs $\int H_2\log H_2\,d\nu_l=J_{m_{vl}}(t)=J_{d_l}(t)+o(1)$ uniformly. In each column
\[
 B_v^a=c_v^a L_v^a/s_a,\qquad
 c_v^a=\frac{d_{n,a}\Delta_{va}}{\beta_a m_{va}}=1+O(n^{-1/4})
\]
by retention. Hence $L_iB_v$ differs from $X_j+tX_l$ by $o(1)$ in every fixed norm. If $|B^a|\le C_a$ with $C_a\ge1$, use $C_B=(1+C_j)(1+tC_l)-1$ for $|B|$. As an operator $\nm B_{\op}=O(1/n)$. Indeed $B=B^j+tH_1 B^l$ and a product with separate column variables satisfies
\[
 \nm{a(v,y)b(v,z)}_{\op}\le \sup_v\nm{a(v,\cdot)}_2\,\nm b_{\op},
\]
by applying the adjoint of $b$ to $f(v)a(v,y)$ and integrating in $y$. Thus Lemma \ref{top} at $\eps=.95$ gives expected posterior mass of the first $\lfloor n^{1.95}\rfloor$ modes at most $480 C_B^2 p+o(1)$.

\subsection{The regular opposite test}
In this paragraph write $L^l/s_l=B^\circ$ as in \sref{\S26}, distinct from $B^l$. Proposition 26.2 gives a projection $\Pi$ on rows and $g_v(z)\ge0$ with bounded joint moments of every fixed order such that
\begin{align*}
 \nm{X_l\Pi-R_l}_{\HS}+|g-1-t\Pi B^\circ|_\star&=o(1),\\
 \E_\pi\left(\int g_v\log g_v\,d\nu_l-\K_{d_l}(t)\right)_+&=o(1).
\end{align*}
Here $|\cdot|_\star$ is the Euclidean norm of the largest $n^2$ singular values. In particular $\nm{L^l M^*}_{\HS}\le C|M|_\star$ by the operator norm and $\nm{L^l}_{\HS}=O(n)$, and $L^l(\Pi B^\circ)^*=X_l\Pi$. Thus $L^l(g-1)^*=tR_l+o_{\HS}(1)$.

Fix a large integer $L_0$. Clip $g$ at $L_0$ to $m$, let $N_v=\int m_v\,d\nu_l$ and put $H_2=m_v/N_v$, except that we replace this by one if
\[
 |N_v-1|>L_0^{-24}
 \quad\text{or}\quad
 \int\psi(g_v)\,d\nu_l>\K_{d_l}(t)+L_0^{-24},
 \qquad \psi(x)=x\log x-x+1 .
\]
Then $0\le H_2\le2L_0$ and for \emph{every} pivot
\[
 \int H_2\log H_2\,d\nu_l\le\K_{d_l}(t)+O(L_0^{-24}).
\]
Indeed on kept pivots this entropy equals $\int\psi(m_v)/N_v+1-1/N_v-\log N_v$ with the integral against $\nu_l$. The last three terms sum to a nonpositive number and clipping decreases $\psi$. The column mean of $g-1$ is $o_{L^2(\pi)}(1)$ by the star norm and centring of $B^\circ$, so the second exception costs $o_n(1)$ at fixed cutoff. The first costs $o_n(1)+O(L_0^{25-160})$ by the 160th moment and Markov. On replaced pivots use the fourth moment and H\"older, and on the rest the normalization error and the same high moment for the tail. Thus
\begin{equation}\label{clip}
 \nm{H_2-g}_{\HS}=O(L_0^{-20})+o_n(1).
\end{equation}
This deliberately uses more moments than would be needed for a first-moment estimate.

The score $L_iB_v$ now differs from $X_j+tR_l$ by $O(L_0^{-20})+o_n(1)$ in $L^2(\pi^2)$. Its fixed $L^r$ norms are $O_r(L_0)$ by the exponential tests. By interpolation and the uniform moments of the pair density, the error tends to zero in $L^2(\mathcal M)$ as $n$ then $L_0$ increase, uniformly in $p$.

Separate the top $n^2$ singular values of $g-1-t\Pi B^\circ$. Their Hilbert--Schmidt cost is $o(1)$ and the rest have operator norm $O(1/n)$ by the bounded Hilbert--Schmidt norm. Thus $B=S+E$ with $\nm S_{\op}=O(1/n)$ and $\nm E_{\HS}=O(L_0^{-20})+o_n(1)$ by \eqref{clip} and the product estimate. Before observing $Y$, project onto the right singular directions $P_>$ of $B$ above $2\nm S_{\op}$. Then $\nm{BP_>}_{\HS}\le2\nm E_{\HS}$ by the triangle inequality on those directions. The complement retains row squared norms $O(L_0)$ since $H_1H_2$ is bounded by $O(L_0)$ and has mean one. Apply Lemma \ref{top} there. By the variational characterization of top mass and $\E_Y\rho_Y=\pi$, the expected posterior top mass for $B$ is
\begin{equation}\label{topreg}
                   O(L_0p)+O(L_0^{-40})+o_n(1).
\end{equation}
The actual spectral split below uses the full bounded product $B$, with $C_B=O(L_0)$.

\subsection{A rank that tolerates conditioning}\label{rank}
At each observation use the full pivot law $\rho_Y$, denoted $\varrho$ in the finite argument. Put $T=\E_\varrho B_v\otimes B_v$. Divide $[1.60,1.95]$ into $\lfloor\sqrt{\log n}\rfloor$ equal subintervals. Choose one minimizing the mass between the ranks $n$ raised to its endpoints, at most $O(C_B^2/\sqrt{\log n})$. Let $r<R<s$ be the integer parts at the endpoints and midpoint in increasing order. Then $r/R,R/s=o(1)$. Pad with zeros and break ties measurably. Use the leading projection $P_r$ and write
\[
 A_v=P_r B_v,\qquad D_v=(I-P_r)B_v,\qquad K_d=\E_\varrho D_v\otimes D_v.
\]
Spectral orthogonality gives $\E_\varrho A_v\otimes D_v=0$,
$\nm{K_d}_{\op}=O(C_B^2 n^{-1.60})$, $\nm{K_d}_{\HS}=O(C_B^2 n^{-.80})$, and both covariance kernels have diagonals at most $C_B^2$. Indeed each is dominated by $T$ in positive order on the finite column space.

\begin{lemma}\label{refresh}
For any fixed number of sequential draws whose conditional laws are bounded by $J_0\varrho$ for a fixed finite $J_0$, and any $q$ distinct positions with $Z_a=A_{v_a},D_{v_a}$ or $B_{v_a}$ chosen in advance,
\[
 \E\int \prod_a |Z_a|^\gamma\,d\nu\le C_B^{q\gamma}+o(1)
                      \qquad(1\le\gamma<2).
\]
The leading constant is independent of $J_0$.
\end{lemma}
\begin{proof}
For each conditional law $\varrho'$ replace $P_r$ in this proof by the leading rank $R$ projection $P'$ of $T'=\E_{\varrho'} B\otimes B$. The replacement error has mean squared norm at most
\[
 C_B^2 r/R+J_0\tr((P_s-P_r)T)+J_0 C_B^2R/s=o(1).
\]
Indeed $(P'-P_r)B=(I-P_r)P'B-P_r(I-P')B$ is an orthogonal sum. The second uses the tail operator bound for $T'$. The first has covariance of rank at most $R$ dominated by $J_0(I-P_r)T(I-P_r)$, so sum its top $R$ eigenvalues. The replaced factors have conditional second moments pointwise at most $C_B^2$ by spectral splitting. Original factors have bound $J_0 C_B^2$. Iterate to bound second moments of all hybrid products. Telescoping the absolute products costs $o(1)$ in first norm by Cauchy--Schwarz pairing each error with the product of the others. Interpolate with the bounded second norms and use the replaced product estimate.
\end{proof}

\section{Sampling at fixed observation}\label{sample}
We state the finite estimate that will remove the leading modes. All constants in it are uniform in the actual observation with the stated bounds. Let $\varrho$ be any pivot law with largest atom $\le e^{-\kappa n}$ and let $F$ now be a nonnegative weight on the retained rows with
\begin{equation}\label{psd}
 m_0\le \E_\pi F\le m_1,\quad F\le K_p,\quad
 L^* F L\preceq J+E,\quad \nm J_{\op}\le J_*,\quad \nm E_{\HS}\le n^{.775}.
\end{equation}
Here $F$ acts by multiplication. The constants $m_0,m_1,J_*$ are fixed positive bounds. The finite constant $K_p$ and $\kappa>0$ may depend on the observation parameter, which is fixed before $n$ grows. Suppose the top $\lfloor n^{1.95}\rfloor$ eigenvalues of $T$ sum to at most $\delta$, and use the split of Supplement \ref{rank}. Suppose $\int H_2\log H_2\le e_2+o(1)$ uniformly, and put
\[
 D_0=e^{-A_j}d_j^{-\mu_j}e^{\mu_l e_2},\qquad
 K(i,v)=\ind_{\{iv\text{ has colour }j\}} h_\Gamma(L_i D_v)
\]
with zero diagonal. Write $C_\times$ for a bound at least one on $1+C_B$ and $|H_1H_2\log H_2|$, using $0\log0=0$. Thus $C_\times$ is fixed in the ordinary case and $O(L_0\log L_0)$ in the regular case.

\begin{proposition}[Compensated history]\label{history}
For each fixed $\eps>0$ and $\eta>0$, if
$C_\times\delta^{1/8}(1+|\log\delta|)$ is sufficiently small, then for any set $V$ of pivots of $\varrho$-mass at least $\eta$,
\[
 \E_{\sigma\otimes\varrho(\cdot\mid V)} K\le D_0+4\eps+o(1),
 \qquad \sigma=F\pi/\E_\pi F.
\]
Smallness can depend on $\Gamma,\eps,\eta,m_0,m_1,J_*$ and the fixed score bounds, independently of $K_p,\kappa$. The split uses $\varrho$ before restriction.
\end{proposition}
We prove this proposition through Supplement \ref{cancel}. The difficulty is the sign of $D_v$. An actual pivot multiplies the column density by $1+B_v$, which is nonnegative. Removing $A_v$ from this factor directly could make it negative. Instead we average pivots in a block, divide out the leading contribution and realize the division by a positive random expansion. This preserves the graph inequality before any signed estimates are taken.

 We can take $\eps<1$ and assume $D_0+4\eps<\Gamma$. The $D_0$ in use are bounded above and bounded away from zero.

\subsection{The unnormalized history inequality}
Consider any $k$ actual pivots forming an ordered clique of colour $j$, $k$ fixed. Let $f,g$ be nonnegative bounded functions on rows and on the product column space with masses $\alpha,\beta$ under $\pi,\nu$. Require $f$ supported on surviving rows and the pivot marginal of $g$ supported on the common neighbourhood. Let $\widehat g_h$ be the marginal densities of $g/\beta$ against their original column laws. Uniformly at any fixed bounds on $f,g$,
\begin{equation}\label{entropy}
 \begin{aligned}
 \iint fg L\,d\pi d\nu
 &\le -k A_j\alpha\beta+
 \beta\int f\log f\,d\pi-\alpha\beta\log\alpha\\
 &\quad+\alpha\beta\sum_{h=j,l}\mu_h\int\widehat g_h\log\widehat g_h\,d\nu_h
        +\alpha\int gP\,d\nu+o(1).
 \end{aligned}
\end{equation}
All mass-weighted terms at zero are zero. In particular the multiplier of the row entropy integral is $\beta$.

To verify this adaptation of \sref{\S40}, first bound both masses below. Use the two marginal laws as trial vectors with the shifts unchanged. The opposite column is free. The row factors change by the product of
$(1+L_i^h\widehat g_h/\tau)_+^\tau$. Remove rows where some $|L_i^h\widehat g_h|>n^{1/3}$. Their mass is $O(n^{-2/3})$ by the operator bounds and their integrated linear contribution is $O(n^{-1/3})$. On the rest the log multiplier is $L_i(g/\beta)+O(n^{-1/3})$. Jensen at the renormalized $f\pi$ on those rows bounds the log row-sum ratio from below by
\[
 \frac{\int f L_i(g/\beta)\,d\pi}{\alpha}
 -\frac{\int f\log f\,d\pi}{\alpha}+\log\alpha+o(1),
\]
using the original retained mass $1-o(1)$. With column density $u$ of mean one, weight $\mu$ and power $h=\tau/(\tau-\mu)$, the log norm contribution changes by
\[
 -(\tau-\mu)\log\E_\zeta u^h=-\int uP_h\,d\nu_h-\mu\int u\log u\,d\nu_h+o(1)
\]
where on the right $h$ indexes the column. This follows by Taylor expansion at one since $u\log^2u$ is bounded near zero, $\zeta/\nu=1+P_h/\tau$ and $P_h$ has bounded second moment. The support term only helps. Apply \eqref{priced} and multiply by $\alpha\beta$. If either mass tends to zero the left side tends to zero by the operator bound. The weighted entropy terms also vanish by boundedness and continuity of $x\log x$ at zero, writing $\beta\widehat g_h$ as the bounded unnormalized marginal. The $P$ term is controlled by Cauchy--Schwarz. This subsequence argument proves uniformity, including for random choices of $f,g$.

\subsection{Selecting a pool and an ordered clique}
Suppose the proposition fails along a subsequence. Retain pivots in $V$ with $\E_\sigma K(\cdot,v)\ge D_0+2\eps$ and $\nm{A_v}_2^2\le h=\sqrt\delta$. Their $\varrho$-mass is bounded below in terms of $\eta,\eps,\Gamma$, since $\E_\varrho\nm A^2\le\delta$. Denote the restricted probability law by $\theta$. Put
\[
 H=2\delta^{1/4},\qquad W=2\Gamma/\eps,\qquad b=W\sqrt H\le1/8 .
\]
In addition to $A$ use both marginal projections $A^{(a)}$ obtained by integrating over the other column. They obey the same individual norm bound, as do the corresponding contractions of the diffuse covariance bound. In what follows an error called negligible can be made arbitrarily small at fixed observation parameters, $\delta$ and $k$, with $n$ taken large last.

Choose $\gamma>0$ small and $\gamma'=\gamma^2/k$. For any of the three arrays $A'$,
$\sum_{R=1,2,4,\dots} R^2\nu'(|A'_v|>R)\le4h/3$
by summing pointwise, with the corresponding column measure $\nu'$. Take more than $8h/\gamma'$ dyadic levels starting at one. Some common level $R$ permits retention of at least half the pivots with
$R^2\nu'(|A'_v|>R)\le\gamma'$ for all three arrays, by Markov and summation. Write $\theta'$ for that conditional law. Put $M=\lceil R^2/\gamma\rceil$. Then $\gamma^{-1}\le M\le M_{\max}$ for a bound fixed before $n$.

For a probability vector $z$ on this pool set
\[
 \mathcal P(z)=\nm{\E_z K(\cdot,v)}_{L^2(\sigma)}^2+
       \nm{\E_z B_v}_{L^2(\nu)}^2+
       \sum_{A'}\int\varphi(\E_{v\sim z}[(A'_v)^2])\,d\nu',
 \quad \varphi(x)=x-\log(1+x).
\]
Choose a \emph{global} maximizer $\omega$ of $\mathcal P(z)-\KL(z\Vert\theta')/t_0$. Here $t_0$ is large but fixed independently of $n$. Derivatives are bounded by $2\Gamma^2+2C_B^2+3h$. Entropy forces full support and first variation gives $\omega/\theta'\propto\exp(t_0\nabla\mathcal P(\omega))$. Subtraction from global maximality gives for every law $z$ there
\begin{equation}\label{max}
 \mathcal P(z)-\mathcal P(\omega)-
  \ip{\nabla\mathcal P(\omega)}{z-\omega}\le \KL(z\Vert\omega)/t_0 .
\end{equation}
The density bound $e^{O(t_0)}$ leaves atoms at most $e^{-\kappa n/2}$ for large $n$. Lemma 32.1 of \cite{S} supplies an ordered colour-$j$ clique of $kM$ vertices with each conditional law $z\le J_0\omega$ for $J_0=c(\kappa/2)^{-k M_{\max}}$, independent of $t_0$. Thus the joint density against $\varrho^{\otimes kM}$ is at most a fixed $J_1$, which can depend on $t_0$. Each conditional law is likewise bounded by a fixed multiple of $\varrho$, as required by Lemma \ref{refresh}. We use $J_1$ only on errors vanishing as $n$ grows.

Each convex summand in \eqref{max} has nonnegative remainder, bounded by $(\log J_0)/t_0$. This bounds the squared deviations of both means. On each deterministic mask $T'=\{\E_{v\sim\omega}[(A'_v)^2]\le H/2\}$ both second moments are at most $J_0$ since $H/2\le1$. The curvature $\varphi''(x)=(1+x)^{-2}$ thus bounds their $L^1(T')$ difference by $\sqrt2(1+J_0)\sqrt{\log J_0/t_0}$. Let $T_*$ intersect the three masks, lifting the marginals. Then $\nu(T_*^c)\le6h/H$.

\subsection{Block averages and masks}
Use brackets $[\,\cdot\,]_r$ for the average in consecutive block $r$ of size $M$. For each array truncate $(A'_v)^2$ at $|A'_v|\le R$, setting it to zero outside. The block average minus its average of conditional means has expected squared $L^2$ norm at most $R^2h/M\le\gamma h$ by martingale orthogonality. The truncated means are bounded above by the full ones. On $T'$ the excess over $H/2$ of the latter has arbitrarily small integrated positive part by \eqref{max}. The exceptional mass due to truncation is at most $kM\gamma'/R^2\le k\gamma'(1/\gamma+1)$. Chebyshev at $H/4$ and a union bound show that we can take masks $G'\subseteq T'$ with $[(A'_v)^2]_r\le H$ in every block. For their lifted intersection $G_*$ the error $\eta_*=\E\nu(T_*\setminus G_*)$ can be arbitrarily small. Write $G_j,G_l$ for the marginal masks.

Put $m(i)=\E_\omega K(i,v)$, $I_*=\{m\ge\eps\}$, $\lambda=m\ind_{I_*}\sigma/Z_0'$ where $Z_0'\ge D_0+\eps$. Then
\[
 \E_\lambda\log m=\log Z_0'+\KL(\lambda\Vert\sigma)\ge\log(D_0+\eps),
 \qquad d\lambda/d\pi\le K_*F
\]
with $K_*$ independent of $K_p$ and $k$. On $I_*$ let $w_i(v)=K(i,v)/m(i)$, so $\E_\omega w_i=1$. The expected squared $L^2(\lambda)$ discrepancy of $[w]_r$ from one is $O_{\Gamma,\eps,D_0}(M^{-1}+(\log J_0)/t_0)$ by martingale orthogonality and \eqref{max}. The analogous statement holds for $[B]_r-\E_\omega B$ in $L^2(\nu)$ with constants depending on $C_B$. Take $\gamma^{1/4}\le1/2$ and discard rows having any $|[w]_r-1|>\gamma^{1/4}$. Their expected $\lambda$-mass is negligible. On remaining rows set $u_i(v)=w_i(v)/[w_i]_r$ within each block and put $u=0$ elsewhere. Thus $[u]_r=1$ on retained rows, $0\le u\le W$ and $|\log[w]_r|\le2\gamma^{1/4}$. Let $z_i$ denote $d\lambda/d\pi$ on retained rows and zero elsewhere.

For precision, first choose $k$ at the fixed parameters, then make $\gamma$ small, form the finite list and $M_{\max}$, then choose $t_0$ sufficiently large for these estimates. This works even if the dyadic choice depends on the graph. No density growing with $n$ can be used in place of the fixed bound above.

\section{Compensation and the signed score}\label{signed}
On retained rows and $G_*$ write
\[
 a_r=[u_i A]_r,\quad d_r=[u_i D]_r,\quad
 b_r=W[|A|]_r,\quad R_r=1+\frac{d_r}{1+a_r}.
\]
Thus $|a_r|\le b_r\le b$ and $0\le R_r=[u_i(1+B)]_r/(1+a_r)\le(8/7)W(1+C_B)$.

\subsection{An exact positive expansion}
Start $f=z_i$, $g=\ind_{G_*}$. Independently in each block given the clique, choose one uniform actual pivot $v$ and multiply $f$ by $u_i(v)$ and $g$ by $1+B_v$. Draw a length $l$ with probability $(1-b)b^l$. For each of $l$ independent uniform auxiliary positions $v'$ in this block, with replacement and a fresh fair sign $\sigma'$, multiply the respective functions by
\[
 \frac{W-\sigma' u_i(v')}{2W},\qquad
 4W|A_{v'}|\ind_{\{\sigma'=\operatorname{sgn} A_{v'}\}} .
\]
Finally multiply $g$ in the block by $1/[(1-b)b^l(1+b_r)^{l+1}]$. These factors are nonnegative. Only the $k$ actual pivots enter the history. Positive $u_i(v)$ implies row survival, and $H_1$ enforces column survival. Set $g=0$ if any length exceeds $N$. For fixed $k,M,N$ all weights are uniformly bounded since $|A_{v'}|\le\sqrt{MH}$ on $G_*$. Thus \eqref{entropy} applies before averaging.

The joint auxiliary factor has mean $b_r-a_r$. Summing lengths gives the expected block multiplier
\begin{equation}\label{geom}
 (1+a_r+d_r)\sum_{l=0}^N\frac{(b_r-a_r)^l}{(1+b_r)^{l+1}}
 = R_r\left(1-\left(\frac{b_r-a_r}{1+b_r}\right)^{N+1}\right).
\end{equation}
To remove $N$ on the signed side one needs more than a pointwise bound. For vector families $\alpha_i,\beta_y$,
\[
 \left|\iint z_i L_i(y)\ip{\alpha_i}{\beta_y}\,d\pi d\nu\right|
 \le\nm L_{\op}\nm{z\alpha}_2\nm\beta_2
\]
by summing coordinates. A product of separated inner products has a tensor representation and the products of the two supremum norms multiply. In the empirical Hilbert space of the block, $a_r$ has this bound $W\sqrt H$ on $G_*$. The same bound holds for $b_r$ and division by $1+b_r$ is a column contraction. Each geometric ratio thus has bound $2b$, while $[u(1+B)]_r$ has bound $W(1+C_B)$. Column masks can be included throughout. Hence the integrated error is $O((2b)^{N+1})$ at fixed parameters and $k$, uniformly in $n,M$. We may first take $n$ large at fixed $N$ and make the truncation error arbitrarily small. For bounded or nonnegative charges below use geometric tail control or domination by the full positive series.

\subsection{The denominator estimate}
All expectations now include the random clique. Define
\[
 X_r^\circ=\E\int z_i[u_i(v)L_iD_v]_r\,d\pi(i).
\]
We claim that the averaged left side of \eqref{entropy} equals
\begin{equation}\label{lhs}
 \sum_r X_r^\circ+O_{K_p}(1)
       +O\big(k(1+C_B)\sqrt{h+\nu(T_*^c)}\big)
       +\text{negligible error}.
\end{equation}
Here and below the one-time bound can use all fixed observation parameters, and is independent of $k,M,t_0,N$. The constant in the term proportional to $k$ can depend on $W,K_*,J_*,m_1$ and the fixed response estimates. In particular it is uniform as $H$ decreases. Expand $\prod R_r$. The constant term costs $\nm L_{\op}\nm z_2$ at most.

For terms from one block, first note that $L^*$ sends a Hilbert-valued row function of norm at most one pointwise to a bounded $L^4$ and $L^6$ vector function, independently of dimension. For a standard normal vector $Z$ put $h_i=\nm{f_i}\operatorname{sgn}\ip Z{f_i}$. Bessel's inequality and $\E Zh_i=\sqrt{2/\pi}\,f_i$ give
$\nm{(L^*f)(y)}^2\le(\pi/2)\E |(L^*h)(y)|^2$ (here $\pi$ inside the numerical constants is the circle constant). Apply Jensen and the adjoint exponential estimate.

In $d_r$ expand a single position $v_a$. For a column tensor $g$ independent of this position when other draws are fixed under the product reference, let $\lambda_a(v)\le J_1$ be the full joint density with the other arguments fixed. Set
\[
 R=\E_\varrho\lambda_a(v) D_v\otimes D_v,\qquad
 R_g(y,y')=R(y,y')\ip{g(y)}{g(y')}.
\]
Then $0\preceq R\preceq J_1 K_d$, $R_g\succeq0$ by the Schur product and $\nm{R_g}_{\HS}\le O(J_1 C_B^2 n^{-.80})\sup\nm g^2$. Pairing with \eqref{psd} and integrating the other positions under the reference gives
\begin{equation}\label{tensor}
 \E\int F_i\nm{L_i(D_{v_a}g)}^2\,d\pi
 \le J_*\,\E\int D_{v_a}^2\nm g^2\,d\nu+
 O(J_1 C_B^2 n^{-.025})\sup\nm g^2 .
\end{equation}
The expectation in the first term on the right uses the actual law. This prevents a large density factor in its coefficient.

Without the denominator, restoring $T_*^c$ costs $O((1+C_B)\sqrt{h+\nu(T_*^c)})+o_n(1)$ by \eqref{tensor} with $g=\ind_{T_*^c}$, since $D_v^2\le2C_B^2+2A_v^2$, $\int A_v^2\le h$ for drawn pivots, and $z\le K_* F$. Use Cauchy--Schwarz with the weight $F$ and $u\le W$. Restoring $T_*\setminus G_*$ costs $O(K_p\eta_*^{1/4})$ by the fourth norm estimate, $\nm{D_{v_a}}_2\le C_B$ and H\"older. The result is exactly $X_r^\circ$.

For the correction $d_ra_r/(1+a_r)$ write $x_y=(A_{v_j}(y))_{j\text{ in block}}$ in the uniform empirical Hilbert space and use the tensor powers of $\ip{u_i}{x_y}$ of degree $l\ge1$ with alternating signs. Zero coordinate $a$ in $x_y$ to obtain $x_y^-$. Replace $\ind_{G_*} x_y^{\otimes l}$ by
\[
 g_l=\ind_{T_*}\ind_{\{\nm{x_y^-}^2\le H\}}(x_y^-)^{\otimes l}.
\]
This removes the selected position from the column tensor. The row tensor may still depend on every draw. On $G_*$ the error is at most
$lH^{(l-1)/2}|A_{v_a}|/\sqrt M$ by telescoping and at most $2H^{l/2}$ by norms. Off $G_*$ within $T_*$ use $H^{l/2}$. Hence its fourth norm is
$O_{H,C_B}((1+l)H^{l/2}(M^{-1/4}+\eta_*^{1/4}))$ by interpolation. The row tensor after $L^*$ has fourth norm $O(K_p W^{l+1})$. Pair with $D_{v_a}$ in second norm and sum, using $W\sqrt H\le1/8$. This error is negligible only after choosing the block size and tolerances.

For the new tensor $\sup\nm{g_l}^2\le H^l$ and $\int\nm{g_l}^2\le hH^{l-1}$ under the actual sampling law. In \eqref{tensor} the principal integral therefore costs at most $2C_B^2hH^{l-1}+2h H^l$. Cauchy--Schwarz with $z\le K_*F$ and row tensor bound $W^{l+1}$ gives total leading cost bounded by a constant times
\[
 (C_B+1)\sqrt h\sum_{l\ge1}W^{l+1}H^{(l-1)/2}
       =(C_B+1)\frac{W^2\sqrt h}{1-W\sqrt H}.
\]
The $n^{-.025}$ errors are summable at fixed parameters. This establishes the degree-one estimate, including the separate cost for the initially removed columns.

\subsection{Terms involving several diffuse factors}
For $q\ge2$ distinct blocks expand one position in each $d_r$ and denominator powers $l_r\ge0$, writing $l=\sum l_r$. Zero all the selected coordinates and use $\ind_{T_*}$ times the product of reduced norm cutoffs. The difference tensor has sixth norm
\[
 O_{H,C_B,q}\big((1+l)H^{l/2}(\eta_*^{1/6}+M^{-1/6})\big)
\]
by the same telescoping, interpolating the second norm with the supremum. Pair by H\"older with the sixth norm $O(K_p W^{q+l})$ of the adjoint row tensor and the $3/2$ norm of the product of the $q$ diffuse factors. The latter is at most $C_B^q+o_n(1)$ by Lemma \ref{refresh}. This leading bound has no dependence on the clique density.

For the replaced column tensor $g$ condition on the other positions under the product reference. Independence gives the expected squared row norm of $L_i(g\prod_a D_{v_a})$ as
\[
 n\iint (L^*L/n)(y,y')\ip{g(y)}{g(y')}
                      K_d(y,y')^q\,d\nu(y)d\nu(y').
\]
Here the power is entrywise. Cut the first kernel at a sufficiently large multiple of $\log n$ using its absolute exponential tail. Two factors cost $\nm{K_d}_{\HS}^2=O(n^{-1.60})$, the rest use $|K_d|\le C_B^2$. Thus the expression is $H^l o_n(1)$ uniformly. Transferring this nonnegative norm estimate costs at most the fixed density $J_1$. Cauchy--Schwarz against the bounded row tensor and summation of the geometric series give a negligible result. This proves \eqref{lhs}.

\section{Entropy costs and cancellation}\label{cancel}
Let $\mathcal Z=\E\alpha\beta$. On $G_*$, $R_r$ is bounded independently of $M$ and differs from one by at most $(8/7)|d_r|$. We have
\[
 \E\iint |d_r|^2\,d\lambda d\nu
 \le W^2 C_B^2/M+W^2 J_1\nm{K_d}_{\HS}.
\]
Indeed for distinct positions the expected absolute overlap is at most $J_1\nm{K_d}_{\HS}$ by the product reference. Thus at fixed $k$ products of the $R_r$ can be replaced by one in $L^2$ on the retained set at negligible cost. In particular $\mathcal Z=\nu(T_*)+\text{negligible error}$, the price term in \eqref{entropy} is $-k A_j\mathcal Z$ and the $P$ term is $O(1)$ up to negligible errors.

\subsection{The row terms}
The initial row density has log bounded above by a one-time constant and auxiliary row factors are at most one. Inserting the actual $\log u_i(v)$ in block $r$ gives
\[
 \E\iint z_i\ind_{G_*}
  \frac{[u_i\log u_i(1+B)]_r}{1+a_r}
  \prod_{s\ne r}R_s\,d\pi d\nu .
\]
The numerator is bounded by $O_W(1+C_B)$. Remove other factors at negligible cost, then the denominator and mask at cost $O_W((1+C_B)(b+h/H))$ plus negligible error. The signed logarithm causes no problem since $u\log u$ is bounded. Integrate the restored column using $\int(1+B_v)=1$. Only now use
\[
 \log u_i(v)\le L_iD_v-\log m(i)-\log[w_i]_r\qquad (u_i(v)>0).
\]
Since $[u_i]_r=1$ on retained rows and $\log m$ is bounded there and on $I_*$, the result is at most
\[
 X_r^\circ-\log(D_0+\eps)+O_W((1+C_B)(b+h/H))
                    +\text{negligible error}.
\]

\subsection{Unequal column weights}
Write $h_a=\ind_{G_a}\prod_r H^{(a)}(v_r)$ for the actual factors on column $a=j,l$, with $H^{(j)}=H_1,H^{(l)}=H_2$ and $v_r$ the selected pivot. Put $Z_a=\int h_a\,d\nu_a$. Write the full trial weight $g=h_j h_l b'$ where $b'$ includes all remaining factors and masks. For positive $\beta$ let $Q$ be the law with density $g/\beta$ and $\mu_*=\max(\mu_j,\mu_l)$. Then
\begin{equation}\label{kl}
 \begin{aligned}
 \sum_a\mu_a\KL(Q_a\Vert\nu_a)
 &\le\sum_a\mu_a\E_Q\log h_a
        +\mu_*(\E_Q\log b'-\log\beta)\\
 &\qquad+\sum_a(\mu_*-\mu_a)\log Z_a .
 \end{aligned}
\end{equation}
Compare $Q_a$ with $h_a\nu_a/Z_a$, increase the coefficients on these nonnegative divergences to $\mu_*$, then bound their sum by the joint divergence against the product. The difference is mutual information. Expand to obtain \eqref{kl}. Multiply by $\alpha\beta$ before averaging. At zero mass all these weighted charges are defined as zero.

We detail the three estimates needed to use this formula.
\begin{enumerate}\setlength{\itemsep}{4pt}
\item On the support of the trial weight the pivot factor contributes $-k\log d_j+o(1)$ to $\log h_j$. To insert $\log H_2$ into a block, replace its numerator in \eqref{geom} by $[u_i H_1H_2\log H_2]_r$. As in the row estimate, the other blocks, denominator and mask can be removed at cost $O_W(C_\times(b+h/H))$ per block plus negligible errors. With the full column restored the integral is at most $e_2+o(1)$ by the pointwise pivot fee bound, product integration and $[u_i]_r=1$. Truncated sums for these signed bounded numerators converge by \eqref{geom}.

\item For the auxiliary charge $\log b'$ drop nonpositive terms. Per block the cost is at most
\[
 -\log(1-b)+l\log(1/b)+\sum_{\rm aux}\log_+(4W|A_{v'}|).
\]
After summing with joint weights the geometric ratio in \eqref{geom} is at most $2b$, so the length costs $O(b\log(1/b))$. Marking one auxiliary position replaces its mean by at most $2W[|A|\log_+(4W|A|)]_r\le8W^2H$. Summing over all marked positions divides this by $1+a_r\ge7/8$ relative to the full weight, by differentiating the geometric sum. These nonnegative bounds also dominate every finite truncation.

\item We need $\E(\alpha\beta Z_a)\le(1+C'\sqrt H)^k$ up to negligible errors, with $C'=O_W(C_\times)$. Insert a fresh column coordinate $x$ of law $\nu_a$ into the product averages, multiplying the numerator at each block by $H^{(a)}(v,x)$ inside its brackets. Its marginal decomposition is $1+A_v^{(a)}(x)+D_v^{(a)}(x)$. On $G_a$ the $A^{(a)}$ term after division is bounded by $C'\sqrt H$ by block Cauchy--Schwarz. For any coefficients $|c_v|\le C$ independent of $x$,
\[
 \nm{[c_v D_v^{(a)}]_r}_2^2
 \le C^2\left(C_B^2/M+
       \max_{u\ne v}|\ip{D_u^{(a)}}{D_v^{(a)}}|\right)
\]
where positions are distinct. At fixed $M$ the maximum tends to zero in mean by bounded density and contraction of the covariance. All terms are bounded on the masks independently of $M$, since $D^{(a)}=H^{(a)}-1-A^{(a)}$ and the empirical second moments of $A^{(a)}$ are bounded there. Telescope using also $R_r-1$ small in mean square. This proves the estimate, including truncated weights by positivity.
\end{enumerate}

For the negative normalizers Jensen under the weights $\alpha\beta/\mathcal Z$ gives
\[
 -\E\alpha\beta\log\alpha\le\mathcal Z\log(\E\beta/\mathcal Z),
 \qquad -\E\alpha\beta\log\beta\le\mathcal Z\log(\E\alpha/\mathcal Z).
\]
We have $\E\alpha\le1$, since actual row factors average to one and auxiliary row factors have mean $1/2$. The column-only auxiliary mean is $2b_r$, giving the series factor $1/(1-b_r)$. Thus
$\E\beta\le((1+\sqrt{H/2})/(1-b))^k$ up to negligible errors. Indeed replace $[1+B]_r$ by $1+\E_\omega B$ in $L^2$, use $|\E_\omega A|\le\sqrt{H/2}$ on $T_*$ and $\nm{\E_\omega D}_2=o(1)$ by the diffuse operator bound and bounded density. All averaged actual factors are bounded. Finally Jensen gives
$\E\alpha\beta\log Z_a\le\mathcal Z\log(\E(\alpha\beta Z_a)/\mathcal Z)$, which suffices since its coefficient in \eqref{kl} is nonnegative. The total of these normalizations is bounded above by $O_W(k C_\times\sqrt H)+O(1)$ up to negligible errors.

\subsection{End of the finite argument}
Insert these estimates and \eqref{lhs} in \eqref{entropy}. The terms $X_r^\circ$ cancel on exactly the same retained rows with the column integral restored. Using $\nu(T_*^c)\le6h/H$ and $\log D_0=-A_j-\mu_j\log d_j+\mu_l e_2$ gives
\[
 0\le k\left[\log\frac{D_0}{D_0+\eps}
         +O\big(C_\times\delta^{1/8}(1+|\log\delta|)\big)\right]
       +O_{K_p}(1)+\text{negligible error}.
\]
The one-time costs include the baseline signed score and initial row log density. No $K_p$ or clique density occurs in the coefficient of $k$. Take $\delta$ as in the proposition, then $k$ large enough at fixed $K_p$, then the sampling tolerances and the truncation so that negligible errors are smaller than the remaining gap, then $n$ large. The contradiction proves Proposition \ref{history}. At $t=0$ one can also take the second column absent from \eqref{entropy} and use the one-column identity directly. In the product formulation $B$ is constant in that variable, so the split and all masks may be chosen on the pivot column alone.

\section{Identifying the limit after compensation}\label{closing}
\subsection{Good observations and type rectangles}
Return to the Gaussian observation, with $F_i$ as in Supplement \ref{lift}. Use $J=L^*CL$ with $C$ multiplication by $C_i$ in \eqref{psd}. Let $E_Y=L^*(F-C)L$. By \eqref{mass},
\[
 \E_Y\nm{E_Y}_{\HS}^2=
 \E_{i,k} C_i C_k(e^{\theta^2\ip{a_i}{a_k}/p}-1)
                \ip{L_i}{L_k}^2=O_p(n^{1.5}).
\]
Indeed the row Gram divided by $n$ has bounded fourth moment, and the bracket has $L^2$ norm $O_p(n^{-1/2})$ by bounded norms and directional tails. The subscript $p$ indicates dependence on the fixed observation parameter. Thus $\nm{E_Y}_{\HS}\le n^{.775}$ with probability tending to one.

Fix a rectangle $E=E_1\times E_2$ of the type algebra, $\eta>0$, $\eps>0$, $\Gamma$ and the stack. Restrict the weight to $E_1$ and clip $F_i$ at $K_p=e^{(C_1+1)/p}$ where $\E_{i,Y}F_i^2\le e^{C_1/p}$ for a fixed constant $C_1$. The cost in mass is at most $e^{-1/p}$. This only decreases $L^*FL$ in positive order. The upper mass bound in \eqref{psd} follows outside a vanishing exceptional set from \eqref{mass}. Discard weights of mass below $\eta$ and observations with $\rho_Y(E_2)<\eta$, at total weighted cost $O(\eta)$. The atom bound holds with high probability. Use the split of the original $\rho_Y$ throughout. Proposition \ref{history} applies with $V=E_2$ and the restricted row weight, then multiply back by its mass and by $\rho_Y(E_2)$.

For ordinary factors, including zero strength, set $\delta=\sqrt p$. The top-mass exception has probability at most $480 C_B^2\sqrt p+o_n(1)$ and costs $O(p^{1/4})+o_n(1)$ in mass by \eqref{mass}. For regular factors choose $\delta=L_0^{-24}$. By \eqref{topreg} the exceptional probability is $O(L_0^{25}p+L_0^{-16})+o_n(1)$, and the cost is bounded by a constant times its square root. In particular the second term is removed only by increasing $L_0$. The smallness requirement in Proposition \ref{history} holds since $C_\times=O(L_0\log L_0)$. The regular fee differs from the desired upper fee by $O(L_0^{-24})$. Thus with
\[
 U=L_i A_v,\qquad V'=L_i D_v,\qquad X'=L_i B_v=U+V'
\]
we have, under the original uncut $\mathcal M$,
\begin{equation}\label{caplimit}
 \int_E \ind_{\chi=j}h_\Gamma(V')\,d\mathcal M
 \le \mathcal D\int_E d\mathcal M+O_\Gamma(\eps+\eta)+o(1).
\end{equation}
The diagonal has vanishing mass by the pair-density moment bound. Here $o(1)$ is in successive upper limits $n\to\infty$, $p\downarrow0$, then in the regular case $L_0\to\infty$. Equivalently fix the tolerance first, the regular cutoff next, then $p$, then the history and sampling parameters, and finally $n$. All assertions at fixed parameters are uniform over good observations, since a sequence of violating observations would contradict the deterministic proposition.

\subsection{The removed component is affine}
Write $\E_0$ for expectation in the original joint limit and $\E_1$ for integration with density \eqref{density}. The total score $X'$ has limit $X=Q_J(\xi)+R$ in the sense of joint tests and second moments under either density, by Supplement \ref{product}. In the regular case this means replacing $X'$ by $X_j+tR_l$ with the stated iterated $L^2$ error before using joint convergence. In particular this replacement does not condition on $Y$.

Let $H'=\sqrt n\ip{a'_i}{b'_v}$ be any retained rectangular entry and $|f|,|g|\le1$ separate row functions. The integral of $f(i)g(v)H' V'$ against $\mathcal M$ is the expected Hilbert--Schmidt pairing of
\[
 \E_i F_i f(i)L_i\otimes a'_i,\qquad
 \E_{\rho_Y}D_v\otimes(\sqrt n\,g(v)b'_v).
\]
The expected squared norm of the first tensor is $O_p(1)$ by applying the operator bound to each coordinate and using $\E F_i^2$. The second squared norm is at most $O(n)\nm{K_d}_{\op}=o_n(1)$ by the same coordinate argument. The same conclusion holds with $H'=1$. Thus $U$ has the limiting pairings of $X$ on constants and linear functions of the $H$ entries with type multipliers. Under $\E_1$ the orthogonal projection of $X$ on this space is
\begin{equation}\label{removed}
             U_0=2\ip{Jm}{\xi-m}+\ip m{Jm}.
\end{equation}
Indeed condition on types, expand about $\xi-m$ and use that $R$ is centred and independent of $\xi$. The Gaussian remainder $G$ is not included in the space of linear test functions.

It remains to rule out residual energy in $U$. At every $i,Y$, spectral orthogonality gives $\E_{\rho_Y}UV'=0$. In $\int(V')^2d\mathcal M$ the replacement $F_i\mapsto C_i$ costs at most
$\E_Y\nm{E_Y}_{\HS}\nm{K_d}_{\HS}=O_{p,C_B}(n^{.75-.80})$.
The missing leading covariance paired against $L^*CL$ costs at most $J_*$ times its expected trace, which goes to zero in the indicated order by Lemma \ref{top} and \eqref{topreg}. With the full covariance restored, $\E_Y\rho_Y=\pi$. Consequently
\[
 \begin{aligned}
 \int (V')^2d\mathcal M&=\E_{\pi^2} C_i(X')^2+o(1),\\
 \lim\int U^2d\mathcal M
 &=\E_1 X^2-\E_0 C_i X^2\\
 &=\E_0 C_i\left(4\nm{Jm}^2+\ip m{Jm}^2\right)=\E_1 U_0^2 .
 \end{aligned}
\]
These are iterated limits, or matching upper and lower limits. The identity uses orthogonality of the centred quadratic and linear parts, first on finite compressions. Bounded $m$ and Hilbert--Schmidt convergence justify the expansion.

Approximate $U_0$ in tilted $L^2$ by finite sums $H^\circ$ of rectangle functions times $1$ or retained $H$ entries. Density follows by measurable Gram--Schmidt, finite truncation, truncating the resulting coefficients and approximating them on the type algebra in the corresponding weighted finite measures. For each fixed approximation the squared distance from $U$ to its finite-graph version converges to $\E_1(U_0-H^\circ)^2$ by the pairings and norm identity. Thus in \eqref{caplimit} we can replace $V'$ by $X'-H^\circ$ with arbitrarily small limiting error, since $h_\Gamma$ is $\Gamma$-Lipschitz. This last expression involves only the original pair. Use \eqref{density}, let the approximation error go to zero, and let $\eps,\eta\downarrow0$. Since $X-U_0=Q_J(\xi-m)+R$, this proves \eqref{integrated} with the actual colour indicator.

\subsection{Disintegration and all translations}
For each fixed test both sides of \eqref{integrated} are finite measures on types. Domination on rectangles gives domination on their algebra and then on the generated sigma field by monotone class. Cancel $C_i>0$. Intersect the full-measure sets for both colours, both tests, all rational strengths, integer caps, rational stacks, and the original tests on the refined types. On each remaining fibre condition on $(\xi,G,N)$ and change variable $\xi=\xi'+m$ under the tilted law. The standard normal law of $\xi'$ and independence give exactly $I_j(\xi'+m,G,N)$ against $h_\Gamma(Q_J(\xi')+R)$. This fixes the sign of the shift. Remove the cap by monotone convergence.

Within any finite initial span of the orthonormalized entries the rational combinations up to the last contributing entry give a dense set. For $z$ in this span the translated integral is continuous. Indeed integrate first over those normal coordinates, writing the integrand after change of variable as $I_j(y,\ldots)$ times the translate by $z$ of the product of the normal density and $e^{Q_J+R}$. This product is integrable by the full moment and spectral monotonicity, since $J\preceq J_1^*+J_2^*$ and $b\le x_1+x_2$. Translation is continuous in $L^1$, also after integrating the other variables by domination. Equivalence under finite shifts makes the version of $I_j$ immaterial. Thus every finite shift is covered without intersecting uncountably many full-measure sets. In finite rank use just the available coordinates, or adjoin independent unused normals.

Finally $\int\E_u G_1G_2\,d\rho$ is the limit of pairings of positive semidefinite graph kernels, by uniform integrability. It is nonnegative. Hence $\{\E_u G_1G_2\ge0\}$ has positive measure. Choose one fibre in its intersection with the preceding full set. This proves Theorem \ref{sim}.\hfill$\square$

\clearpage
\section{Finite inequalities and witness data}\label{arithmetic}
All decimals in the tests denote rationals. The three arrays for this edition are in the source of this article, after the end of the document. Between the named delimiters concatenate the lines beginning with \texttt{\%|}, removing this prefix and the line breaks. Append one line feed for the third array only. They are JSON arrays of integers and subarrays. No optimisation is needed. We give the decoding rules, the inequalities to check and bounds on the rounding errors. Code for searching or replaying the witnesses is separate from this text.

\subsection{What is imported}
Use the following files at exactly the revisions in \cite{S,V}. All indices into lists and all digit positions start at zero. Here $L=10^{12}$.
\begin{enumerate}\raggedright
\item Read the heights $LF_0(i/400)$ from \texttt{revision3/profile.txt} of \cite{V}, with reflection. The comparison of this polygon with the fine grid is on p.~10 there. We need the \emph{uniform} bound for all pairs of orders. The relevant induction in \texttt{Heat/Induction.lean} uses \texttt{Heat.exists\_safe} and \texttt{Heat.uniform\_bound}. Its inputs come from \texttt{Heat.Proof.criterion} in \texttt{Heat/Close.lean} and the certificate \texttt{Heat.Proof.certified} in \texttt{Heat/Pay.lean}. The inputs to \texttt{Heat.Scalar.upgrade} in \texttt{Heat/Reduction.lean} are \texttt{Heat.Scalar.checked} in \texttt{Heat/Inputs.lean} and \texttt{Heat.Schedule.unconditional} in \texttt{Window/Final.lean}.
\item For regular fees use \sref{Theorem 55.1} and the tariff data in \texttt{Subthree/RateData.lean} of \cite{S}. The certificate interface is \texttt{Subthree.Regular.Point.cover} in \texttt{Tariff.lean}, together with \texttt{Subthree.Regular.gaussian\_balls} in \texttt{BallBridge.lean} and \texttt{Heat.Schedule.ratesPaid} in \texttt{Window/Price.lean} of \cite{V}. For the independent lower bounds use \sref{Theorem 56.1 and Proposition 57.1}, the rows of \texttt{Subthree/Minima.lean}, \texttt{Subthree.Marginal.checked\_pairs} and \texttt{checked\_fourier} in \texttt{FullRows.lean}, and \texttt{PairRow.lower} in \texttt{ChooseRecord.lean}. We import these analytic and numerical results. We do not infer an analytic inequality just from a printed integer.
\item Single-column and two-column records are numbered $(i,j)$ as in the function \texttt{source} in the root \texttt{check\_exact.py} of \cite{V}. Read block $i$ from \texttt{upstream/Rows004.lean} through \texttt{Rows184.lean} in steps of 20. After the block index, take the first nine integers for the first single. In a high block take the next nine for the second single and then groups of fifteen for the pairs. For $i<200$ take joint record $j-2$ of \texttt{joints}$i$ from \texttt{Subthree/Joint/Cases} files of \cite{S}. Each contains two cap codes and twelve quadruples (minimum index, cutoff code, two side codes). For $i=200$ take both parts from entry $j-2$ of \texttt{revision3/prices.json} in \cite{V}.
\end{enumerate}

For clarity the fee lookup for $t>0$ is as follows. The 526 integers of the rate file are indexed by $i=236,\ldots,761$. Use digit $j$ in base $10^{16}$, divided by $10^8$. Minimize over positive digits at $i\le\lfloor1000p\rfloor$, $j\ge k$, where $k$ is the first of
\[
 12,18,22,25,27,29,31,33,34,\ldots,40,42,44,\ldots,98
\]
at least $100t$. Multiply by $t^2$. Require a nonempty set. At zero use zero. The bound goes in the required direction by monotonicity in density and the nonnegative series for $\K_p(t)/t^2$. In the new tests multiply by the opposite weight and check $K_j\le J_j$ with the ordinary fee evaluated at the same lower density.

\subsection{Individual records before transport}
For a single with fields $(s,w,0,p,*,A,*,C,*)$, use $(w/L,1,0)$ and $(A/L,C/L)$, checking $p<s$ and $s/L$ at most the oriented degree at the cutoff. The threshold is $p/L$. Use \texttt{Subthree.listed\_price} in \texttt{Pool/ListedPrice.lean} of \cite{V}, with \texttt{Subthree.Listed} in \texttt{Listed.lean} of \cite{S}, and \vref{pp.~2--3, (1)} as explained in Lemma \ref{old}. This uses the certified rounded plan directly. The corresponding analytic test in the printed argument is \sref{Proposition 3.1}, which allows an arbitrarily small price loss. A reversal swaps colours, including the prices.

For pairs the fields of interest are $w,u,p,q,P,Q$ at positions $1,2,3,4,9,10$. Require $p<P$, $Q<q$. The sites have densities $(p,Q)/L$, weights $(L/w,u/w)$ and caps given by the lowest base-$10^{16}$ digits of the cap codes divided by $L$. Take for each site the maximum of $.12$ and the regular coefficients on the \emph{opposite} sides of the twelve tests. These coefficients are digit 10 of a side code divided by $L$, exact hundredths. Check that the maximum is at most $.44$.

Here are more details of the scalar check, to specify what is carried over from the earlier prices. Perform the test \texttt{inner} in \texttt{revision3/joint.py} of \cite{V}. The four former support entries $6,8,12,14$ may be set to $L+u$ for this test. They are not used by the scalar argument. Check the $.12$ fee and the resulting variance bound at most 5 in each site. Put the smaller variance in the second position. Use both orientations of each of the six bands for that variance with endpoints
$0,.055,.14,.235,.285,.340,5$ as in the marginal table. A row $(\mathrm{band},j,i,k,V,*)$ of that table assigns coefficients $(i,j)/50$ and log multipliers $(-k,k)/200$, reversed together for the second orientation. In the notation of \sref{\S54}, all slots are base-$10^{16}$ digits divided by $L$.
\begin{itemize}
\item The cutoff supplies $(a,H,\rho,m)$, with $H\ge a/(1-\max(t-q))$, $\rho f(a)\ge a$. The side supplies $\beta,C,p^*,P',P$, two pairs of log bounds for $J(v),J(t)$, a regular fee bound and $r$. Verify $0<\beta<1$, $0\le v=(t-(1-\beta)r)/\beta\le t\le r$, and $P\ge P'>0$. Here $q=\beta v$ locally. Verify (54.1) and the upper bounds for $C,p^*$ in (54.2), then (54.4) with (54.3) evaluated using the supplied slots.
\item Rounded auxiliaries are allowed in that proof. The small-mark cutoff need only dominate the maximum on that region. The ratio $\beta[f(H/\beta)-f(vH)]/f(H)$ increases weakly with $H$ by the exponential series, whose coefficient ratios $\beta(\beta^{-n}-v^n)$ increase. Also $f'(cH)/H$ increases for $c>0$. Thus the same upper bounds for excesses hold. Use the chosen $1+p^*$ throughout the slope comparison, including in the denominator of the lower slope. Compare the independent minimum entry $V/10^8$ strictly with $\sum P'_j$. These are comparisons of upper budgets, so Lemma \ref{reuse} applies unchanged.
\end{itemize}
For $i=200$, a gain may multiply both caps by $1+\mathrm{gain}/10^6$. Match the 159 indices in \texttt{reductions.tsv} in order to the first integers of the records in \texttt{Window/Records.lean} in \cite{V}. All other gains are zero. Apply the price argument of \vref{pp.~5--10}, in particular \texttt{Heat.Schedule.Row.sound} of \texttt{Window/Closure.lean}, with the original records. The replay \texttt{grants} in \texttt{revision3/windows.py} gives 1,410 scaled cases, 233 global cases and 265 paired cases with 55,947 intervals and 111,894 endpoint tests. In the paired cases the least margin exceeds $3.30\cdot10^{-7}$. Use this gain only after the original scalar test. Check the gain also against both slots in \texttt{Heat/Inputs.lean} and verify that the window coefficients are the same $t$'s as in the corresponding joint test, hence no larger than the recorded $r$'s.

\subsection{The two polygons and the prices}
In all interval records use degree units of $10^{-6}$. A transported plan is
$[a,b,i,j,\epsilon,m,n]$. Reverse record $(i,j)$ if $\epsilon=1$, set the weights to $(1,m/10^6,n/10^6)$ and check the last two against \eqref{transportfactor} at their respective minimum thresholds. At a degree $d$ the thresholds are
$p_1=d-10^{-8},\ p_2=1-d-10^{-8}$.
At both ends take $A_j$ to be $-\log D_j-\mu_j\log p_j$ rounded up to trillionths. For each price check $A_j>\mu_j F(1)$ and round $B_{\mu_j}(A_j)$ up to trillionths, maximizing over the \emph{previous} reflected grid. At each required knot check that the height minus the left side of \eqref{cost} divided by $w+\mu_1+\mu_2$ is positive. Apply the interpolation following Lemma \ref{old}. In every list require consecutive intervals with the stated outer ends.
\begin{enumerate}
\item \texttt{off.json} contains rows $[i,j,h,k,\text{plans}]$ for successive chords from index 57 to 81. Their heights are $(h,k)/L$. Use reversed $(90,1)$ up to $.61$, the plans to $.835$, then $(47,0)$. Check the two ends of each chord. Round intervening grid heights up to trillionths.
\item \texttt{descent.json} consists of heights in trillionths, rows and $[1092291,\text{plans}]$. Row $[i,A,B,\text{plans}]$ treats the unit interval of indices starting at $i$ with the corresponding consecutive heights. Each of $A,B$ is a cutoff followed by a single record address, reversed for $A$. The plans fill the interval between cutoffs. An empty list here keeps both old heights. On both polygons check the matching end heights, all new heights at most the old ones and reflection. The last list of plans treats $[.5,.62]$ at index 200 and height $\baseexp/2$. Finish with $(163,0)$.
\item \texttt{strong.json} consists of $1087240$, a list of pairs (central plan, binary tree) and three transported plans on $[.548,.566]$, $[.566,.584]$ and $[.584,.62]$. Finish with the same single. Check at index 200 and height $\exponent/2$. A central plan is $[a,b,m,n,u,v]$ with weights $(1,m/10^5,n/10^5)$ and $(-\log D_1,-\log D_2)=(u,v)/10^7$. The threshold and price rules are unchanged. For all local tests use the lower endpoint threshold in each colour, attained at opposite ends.
\end{enumerate}

\begin{center}
\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$a$&$b$&$m$&$n$&$u$&$v$\\
\midrule
500000 & 502000 & 222220 & 221781 & 8490993 & 8385555\\
502000 & 504000 & 225166 & 219407 & 8673086 & 8207698\\
504000 & 506000 & 223573 & 221073 & 8698896 & 8178787\\
506000 & 507000 & 234767 & 222053 & 8761563 & 8147000\\
507000 & 508000 & 254289 & 223960 & 8786260 & 8172945\\
508000 & 509000 & 254499 & 223735 & 8844368 & 8120091\\
509000 & 510000 & 250930 & 194302 & 8769258 & 8125102\\
510000 & 512000 & 251130 & 193887 & 8854224 & 8052665\\
512000 & 514000 & 254492 & 194115 & 8946427 & 7989190\\
514000 & 516000 & 261393 & 193619 & 9037756 & 7932805\\
516000 & 518000 & 269869 & 185513 & 9133348 & 7866683\\
518000 & 520000 & 265420 & 154352 & 9090746 & 7845583\\
520000 & 522000 & 265481 & 153825 & 9207837 & 7767801\\
522000 & 524000 & 299540 & 155650 & 9296220 & 7812303\\
524000 & 526000 & 299405 & 155085 & 9422880 & 7735647\\
526000 & 528000 & 298526 & 149875 & 9522608 & 7668123\\
528000 & 530000 & 302509 & 149595 & 9647671 & 7608903\\
530000 & 535000 & 299078 & 137129 & 9682257 & 7573427\\
535000 & 540000 & 297555 & 123903 & 10009741 & 7356128\\
540000 & 548000 & 305813 & 94621 & 10199877 & 7241621\\
\bottomrule
\end{tabular}\par
\smallskip
The twenty central plans in integer units.
\end{center}

Before the stronger diagonal check there are 1,230 transported intervals and 5,075 price checks. The least normalized gap is greater than $6.98\cdot10^{-9}$. The last 47 price checks have gap greater than $1.16\cdot10^{-7}$. These last checks cover both ends of the 20 central plans, both ends of the three transported plans and the final single column. All final exponential comparisons are strict.

\subsection{A tree for each central interval}
Start at $[0,8]^2$ in $(v,w)$, now the two variances. Check $-2\sum\mu_j\log p_j\le8$. At $[0,L',R']$ bisect the longer side, first on a tie, giving the lower half to $L'$. At a leaf the entries in order are an initial test, a list of strips if still needed and a mixture test if still needed. Recompute $S,U_j,W_j$ at the four corners for \emph{each} choice of coefficients. Write $S_-,S_+$ for the extreme values, $S_m$ for their midpoint.

Whenever $S$ has floor $A$ we need a concave lower bound for $F(\max(S,A),D)$. If $\max(S_-,A)\le D^2$ use the constant at $\max(S_+,A)$. Otherwise take the minimum of $F(A,D)$ and the tangent at $\max(S_m,A)$ evaluated at the original $S$. This follows from \eqref{diff} and convexity above $D^2$.
\begin{enumerate}
\item The first test $[b,d,e]$ sets $B=b/10^4\in[0,2)$ and uses $D=d/100,e/100$ respectively to exclude $(B,0),(0,B)$ in \eqref{zeroloss}. The floor is $.37^2$, with $r=t=.40$. Require the lower bound to exceed the charged sum at every corner. This suffices by concavity after subtraction of exponentials of affine functions. Stop if $B=0$.
\item Start the list with upper total $2B$. A strip $[i,j,k,d]$ has lower total $i/10^4$, coefficients $r=j/100,t=k/100$ and $D=d/100$. Check descending totals, nonincreasing coefficients in $[0,.25]$, and $3S_+\le4$. Use \eqref{stripA}. In a three-entry strip $[i,j,d]$ take $k=j$ and bound both exponentials $e^{\pm D}$ inside the square root by $e^{|D|}$. A fifth entry $h$ instead calls for \eqref{stripB} with its own floor $.08$ and norm parameter $h/1000$. Check both norm conditions using the floored maximum.
\item In \eqref{stripA} majorize $c^2=(2\Phi(\sqrt S/2)-1)^2$ by its tangent at $S_m$, of slope $c\phi(\sqrt{S_m}/2)/\sqrt{S_m}$ there. This derivative decreases since $c/\sqrt S$ is an average of the decreasing density. In both strip tests majorize the square root by $(x+q_0)/(2\sqrt{q_0})$ at radicand $x$, where $q_0$ is the average radicand at $S_m$ and the two extreme allocations of the middle total. Subtract the charged sum. For each fixed allocation the resulting lower gap is concave in $(v,w)$, and at fixed variances it is concave in $(T'_1,T'_2)$, since all subtracted variable terms there are positive multiples of exponentials. Thus check strict positivity at just the four variance corners and the two extreme allocations of \emph{both} end totals. The new upper total is the lower end. At zero stop. Otherwise use the last upper total as $T$, even for an empty list.
\item The last test $[i,j,d,\text{cuts}]$ has $r=i/100,t=j/100$ in $[0,.40]$ and $D=d/1000$. Check $S_->D^2$ and take $F_0$ to be the positive tangent at $S_m$. For $g$ use the smallest corner value of its upper constraint in Section \ref{mixtures} minus $2\cdot10^{-8}$. For $\Delta$ use the largest corner ratio. Indeed both numerators before division for the upper ratio tests are convex, as each $W_j-U_j$ has a constant nonnegative coefficient multiplying a single exponential. Compare with a multiple of the affine denominator. For $l,w'$ take minimum corner numerators divided by maximum $F_0$, and for $C$ use $S_-$ in the numerator and minimum $F_0$ below. Each individual exponential attains its minimum at a corner. Round $g,l,w'$ down and $\Delta,C$ up.
\item At $s_0=\lfloor1000\sqrt{S_-}\rfloor/1000$ take sufficient prices $P,R$ in millionths for $h=0,\min(r,t)$ respectively. Empty cuts require $g>P\min(B,T)$. Otherwise check $P>0$. A leading 1 chooses \eqref{four}, otherwise use \eqref{three}. Each pair $[j,e]$ takes $d=j/100$ with $8\le j\le44$ strictly increasing, and upper endpoint $e/10^6$, strictly above the previous one. Exactly the last pair has $e=-1$, meaning the final bound in \eqref{qmax}. Check the strictly positive denominator $b_d$ before using \emph{either} rule. Check the indicated endpoints and any required crossing from Section \ref{mixtures}, including a crossing whenever its enclosure can meet the interval. Require strict exclusion at every test.
\end{enumerate}

Here are details to reproduce the choice of prices in \eqref{mills}. Let $A(z),B(z)$ be the two Mills ratios in order, and write
$P(z)=((1-h)^2/s_0-A(z)-h^2B(z))/(A(z)+B(z))$.
On the millionth grid from 0 to 3 bisect 23 times, rounding midpoints down. At a midpoint move the left end there if the derivative in \eqref{mills} with price \emph{held fixed} at $P(z)$ is strictly negative, the right end otherwise. Use $P(z)$ at the right end, round down its upper enclosure in millionths, add two units and truncate below at zero. Try zero first if this is at most two units, then try the proposed price plus $0,5,10,50,100,200,1000$ units in order. For acceptance bisect the derivative of the difference in \eqref{mills} on $[-2,3]$, using $R'(x)=1+xR(x)$, to adjacent millionths. Require a negative derivative at the left point, nonnegative at the right, the left tangent nonnegative at the right point and nonnegative value there. Convexity proves the global assertion. This check also gives zero at $(.37,.40)$.

\subsection{The scalar mark check}
For \eqref{marktest} the remaining box in $(B',y,d)$ is
$[1/200,9]\times[0,5/7]\times[.08,.44]$.
Here are explicit bounds that avoid subtraction near zero. Write a cell as $[B,U]\times[y,z]\times[d,e]$, put $c=.4$, $p=e^{-cyB}$, $q=e^{-czU}$ (the exponential base is understood), and $g(a,b)=(1-e^{-ab})/b$.
A lower bound for the braces on the right is
\[
 (1-d)N(1-cz,U)+dN(1,U)+N(y,U)
\]
by the integral for $N$. Use $H_0\le(1-e)p+e$ on the left. The extremes for $u_1$ occur at $(B,y,d),(U,z,e)$ and for $u_2$ at $(B,z,d),(U,y,e)$ in increasing order. This follows on differentiating the two ratios, using $1-(1+c)z\ge0$. For upper bounds on $u_j/B'$ use respectively
\[
 \frac{e\,g(cz,B)}{(1-e)q+e},\qquad
 \frac{e\,g(1-y,B)+(1-e)p\,g(1-(1+c)y,B)}{(1-e)e^{-cyU}+e}.
\]
For the second, first increase $d$ and decrease $y$, then split the numerator using $p-r'$ at the new $y$ and use that $g$ decreases in its second argument. In both denominators of \eqref{marktest} lower $k$ to $(1-e)/e$ and minimize the squared sum of roots at the two endpoints of the enclosed $u_j$ range in $[0,1]$, by concavity of the sum. If these bounds do not prove the comparison, bisect the dimension maximizing
\[
          (U-B)/(U+.5),\qquad 3(z-y),\qquad 1.3(e-d).
\]
The order of splitting has no role in acceptance. The run closed 2,149 cells.

\subsection{Enclosures and sizes of the checks}
Use rational comparisons or closed intervals on the lattice $10^{-26}\mathbb Z$, rounding both ends out at each operation. Use integer square roots with the upper end increased by one unit. In particular a test of strict positivity requires a strictly positive lower end.
\begin{itemize}
\item For $e^{|x|}$ use Taylor through degree 24 at $|x|/64\le.75$ with one last term extra for the upper tail, then square six times. Reciprocate for negative arguments. The earlier scalar replay uses its own degree 35 rule directly up to 6 with the same tail allowance.
\item For logs reduce by powers of two and inversion to $1\le x\le3$. Sum $2\sum z^{2j+1}/(2j+1)$ through power 111 with $z=(x-1)/(x+1)$, adding $2z^{111}$ for the upper tail. For $\pi$ use $16\arctan(1/5)-4\arctan(1/239)$ with 48 terms and the next-term bound.
\item For $0\le x\le8$ use $\Phi(x)=1/2+\phi(x)\sum_{j\ge0}x^{2j+1}/(2j+1)!!$ through $j=144$ with one last term extra above. Use symmetry and $\Phi(8)\le\Phi(x)\le1$ beyond 8. Positive series may stop earlier when the term is within one lattice unit and all subsequent ratios are at most $1/2$.
\end{itemize}
There were 2,160 terminal rectangles, 4,221 strips of the first kind and 1,706 of the second. The counts below group the two extreme allocations in a strip at fixed total and variance corner into one comparison. The last column rounds the smallest certified positive differences down.
\begin{center}
\small
\begin{tabular}{@{}lrr@{}}
\toprule
Test&Comparisons&Lower margin\\
\midrule
Initial allocations \eqref{zeroloss}&17,280&$2.25\cdot10^{-7}$\\
Quadratic bound \eqref{stripA}&33,768&$2.08\cdot10^{-7}$\\
Norm bound \eqref{stripB}&13,648&$3.00\cdot10^{-7}$\\
Single loss bound&146&$1.10\cdot10^{-4}$\\
Mixture \eqref{three}&17,543&$3.51\cdot10^{-8}$\\
Mixture \eqref{four}&21,648&$3.14\cdot10^{-8}$\\
\bottomrule
\end{tabular}
\end{center}
These margins measure the scalar exclusions at the indicated steps. They are distinct from the slack in \eqref{cost}. In particular the numerical checks make no test of Theorem \ref{sim}.

\subsection{Identifying this calculation}
The following SHA-256 digests identify the inputs of this numerical edition. The first three are the exact byte sequences recovered from the source as specified above. The last three refer to the public files in \cite{S,V}. The identifiers fix which proofs, tables and witnesses were used. The inequalities are the checks described above.

\begingroup\small\raggedright
\newcommand{\digestrow}[2]{\par\smallskip\noindent #1\par\nobreak{\footnotesize\ttfamily #2\par}}
\digestrow{First replacement, \texttt{off.json} (3,539 bytes)}{d9a65076fbc40eb9b1e6b6800a90e0b80a66782cc321fe0e75fb450051892729}
\digestrow{Second replacement and fallback, \texttt{descent.json} (48,790 bytes)}{6f4ca33114a8919bab7720fc120164ad15f4959d8e39db5316db5d7f9c92f627}
\digestrow{Translated tests and diagonal prices, \texttt{strong.json} (365,864 bytes)}{5f1287cb0bdbd8d5fb6334d869d4050ca796708714bfd979af41672af8adf3ca}
\digestrow{Sukhatankar, \texttt{Paper/ramsey-proof.tex}}{6a71a837e28d379859bbf8465586e9f6f5448ac004699ed9d951fab117d7f847}
\digestrow{Sukhatankar, \texttt{Subthree/RateData.lean}}{0a845759a95985355b03ed39aa3c963fef91194769b5071f730501e90ad4a02b}
\digestrow{Grenfell, \texttt{revision3/pooled-prices.tex}}{de253cc786b764af1555940e143a5f9ef1f255cbf60651f0f7b6830428850d81}
\endgroup

\clearpage
\phantomsection

\end{document}